\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Ncl}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\ab}{_{\mathrm{ab}}}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\syl}{syl}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\IA}{IA}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\sgn}{sign}

\begin{document}

\title[Counting normal roots of separated words]{Counting normal roots of separated words}
\author{Fereydoun Memarzanjany}
\date{2 January 2027}

\begin{abstract}
In a free group, $r$ is a normal root of $u$ if $u$ lies in the normal closure of $r$. For nonzero integers $m,n$ we count the normal roots of $X^mY^{-n}$ in $F(X,Y)$ up to conjugacy and inversion. In time polynomial in $|m|+|n|$ we give a straight-line program for each class. Pairs of divisor chains specify marked cyclic amalgams. Folding a finite graph tests one-relator generation, and extending the height interval by one vertex supplies the relator. There are fewer than $4(mn)^2$ classes, exactly $1+\min(\alpha,\beta)$ for $|m|=p^\alpha$, $|n|=p^\beta$ with $p$ prime. For $T^dUT^{-d}V^{-1}$ in $G*\langle T\rangle$, with $G$ free, $d>0$, $U,V\ne1$ in $G$ and $[U]\ne[V]$ in its abelianization, we count the classes disjoint from $G$. The others correspond to common normal roots of $U,V$ in $G$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The normal-root counting problem and main results}
Let $F$ be a free group and let $u \in F$. An element $r \in F$ is called a \emph{normal root} of $u$ in $F$ if $u$ belongs to the normal closure $\Ncl{r}_F$ of $r$ in $F$, that is, if imposing the single defining relation $r = 1$ in $F$ forces $u = 1$. By Magnus's theorem on equal normal closures~\cite[\S 6]{Magnus1930} (see also~\cite[Chapter~II, Proposition~5.8]{LyndonSchupp1977} and~\cite[Theorem~1.3.3]{LintonNybergBrodda2025}), two elements $r, s \in F$ satisfy $\Ncl{r}_F = \Ncl{s}_F$ if and only if $r$ is conjugate in $F$ to $s$ or to $s^{-1}$. Counting the normal roots of $u$ up to conjugacy and inversion is therefore equivalent to counting the one-relator normal subgroups $\Ncl{r}_F \trianglelefteq F$ that contain $u$, or equivalently the marked one-relator quotients $F \twoheadrightarrow F / \Ncl{r}_F$ in which $u$ maps to the identity.

\begin{definition}[Normal roots and orientation conventions]\label{def:normal-root}
Let $F$ be a free group and $u \in F$.
\begin{enumerate}
\item An element $r \in F$ is a \emph{normal root} of $u$ in $F$ if $u \in \Ncl{r}_F$.
\item Two elements $r, s \in F$ are \emph{unorientedly conjugate} in $F$ if $r$ is conjugate in $F$ to $s$ or to $s^{-1}$. An equivalence class under this relation is called an \emph{unoriented conjugacy class} (or \emph{unoriented class}).
\item An equivalence class under conjugation alone ($r = g s g^{-1}$ for some $g \in F$) is called an \emph{ordinary conjugacy class}.
\end{enumerate}
Unless explicitly stated otherwise, counts of normal roots below refer to unoriented conjugacy classes.
\end{definition}

For every nonidentity word, passing between unoriented and ordinary conjugacy classes simply doubles the count.

\begin{lemma}[Orientation doubling]\label{lem:orientation}
Let $F$ be a free group and let $u \in F \setminus \{1\}$. No normal root $r$ of $u$ is equal to $1$, and no nonidentity element $r \in F \setminus \{1\}$ is conjugate in $F$ to $r^{-1}$. Consequently, every unoriented conjugacy class of normal roots of $u$ in $F$ is the disjoint union of two ordinary conjugacy classes, represented by any member $r$ and its inverse $r^{-1}$. Moreover, if the image $[u]$ of $u$ in the abelianization $F\ab = F/[F,F]$ is nonzero, then every normal root $r$ of $u$ satisfies $[u] = b[r]$ in $F\ab$ for a unique nonzero integer $b \in \Z \setminus \{0\}$, with $[r] \neq 0$ in $F\ab$.
\end{lemma}

\begin{proof}
Since $\Ncl{1}_F = \{1\}$ and $u \neq 1$, every normal root $r$ of $u$ satisfies $r \neq 1$. If $g r g^{-1} = r^{-1}$ for some $g \in F$, then $r g = g r^{-1}$ and hence $(gr)^2 = g (r g) r = g (g r^{-1}) r = g^2$; since roots of powers in a free group are unique (the centralizer of $g^2 \neq 1$ is cyclic, and $g^2 = 1$ forces $g = 1$), $(gr)^2 = g^2$ implies $gr = g$ and hence $r = 1$. Thus $r$ and $r^{-1}$ are never conjugate for $r \neq 1$. Finally, if $u \in \Ncl{r}_F$, write $u = \prod_{\nu=1}^M g_\nu r^{\epsilon_\nu} g_\nu^{-1}$ with $g_\nu \in F$ and $\epsilon_\nu \in \{\pm 1\}$. Projecting to the free abelian group $F\ab$ (written additively) gives $[u] = b[r]$ with $b = \sum_{\nu=1}^M \epsilon_\nu \in \Z$; when $[u] \neq 0$, torsion-freeness of $F\ab$ ensures $b \neq 0$, $[r] \neq 0$, and uniqueness of $b$.
\end{proof}

To state uniform deterministic complexity bounds for outputting witnesses without relying on unproven polynomial bounds on the expanded reduced lengths of composite-exponent normal roots, we represent output words by signed straight-line programs.

\begin{definition}[Signed straight-line programs and input model]\label{def:slp}
Let $F$ be a free group and let $w_1, \dots, w_k \in F$ be supplied terminal words. A \emph{signed straight-line program} $\mathcal{P}$ over $(w_1, \dots, w_k)$ of step length $s \ge 0$ consists of:
\begin{enumerate}
\item slots $0, 1, \dots, k + s$, where slot $0$ evaluates to the identity $1 \in F$, slots $1, \dots, k$ evaluate to $w_1, \dots, w_k$, and for every integer $j$ with $1 \le |j| \le k + s$, the signed reference $j$ evaluates to the slot-$j$ word if $j > 0$ and to the inverse of the slot-$(-j)$ word if $j < 0$;
\item for each step $q = 1, \dots, s$, a pair $(i_q, j_q)$ of signed references with $|i_q|, |j_q| < k + q$, assigning to slot $k + q$ the product in $F$ of the evaluations of $i_q$ and $j_q$;
\item a designated signed output reference $o$ with $|o| \le k + s$.
\end{enumerate}
The \emph{size} of $\mathcal{P}$ is $k + s$ (plus the expanded word lengths of the terminal words $w_1, \dots, w_k$ when those terminals are themselves words over a free basis of $F$). Free cancellation during evaluation is not required for the definition of $\mathcal{P}$. Throughout this paper, all algorithmic running-time bounds are stated in the \emph{expanded-word input model}: an input $X^m Y^{-n}$ has input size $|m| + |n|$ (matching the length of the expanded word $X^m Y^{-n}$), and a separated word $T^d U T^{-d} V^{-1}$ has input size $L_{\mathrm{in}}=2d + |U| + |V|$, where $|U|$ and $|V|$ are the lengths of the supplied words $U, V$ in a free basis of $G$. Each basis letter is a symbol that can be copied and compared for equality in one step. For an arbitrary basis with decidable equality this is an oracle cost convention. One can rename the letters actually seen by indices at most $L_{\mathrm{in}}$ using $O(L_{\mathrm{in}}^2)$ comparisons. All subsequent operations on these indices and program references have polynomial bit cost. We make no time bound in terms of binary exponent lengths alone, nor any polynomial bound on expanding the output.
\end{definition}

For nonzero integers $m, n \in \Z \setminus \{0\}$, let $N(m, n)$ denote the number of unoriented conjugacy classes of normal roots of $X^m Y^{-n}$ in the rank-two free group $F(X, Y)$ with free basis $\{X, Y\}$. Because the basis automorphisms $X \mapsto X^{\sgn(m)}$, $Y \mapsto Y^{\sgn(n)}$ and $(X, Y) \mapsto (Y, X)$ (inverting the swapped word $Y^m X^{-n}$) preserve normal closures and induce bijections on unoriented conjugacy classes and on straight-line programs, we have $N(m, n) = N(|m|, |n|) = N(n, m)$.

\begin{theorem}[Counting and constructing normal roots of $X^m Y^{-n}$]\label{thm:independent}
Let $m, n \in \Z \setminus \{0\}$.
\begin{enumerate}
\item \emph{Combinatorial bijection and polynomial upper bound.} Put $\bar{m} = |m|$ and $\bar{n} = |n|$. The unoriented conjugacy classes of normal roots of $X^m Y^{-n}$ in $F(X, Y)$ stand in bijection with the accepted strict divisor chains for $(\bar{m}, \bar{n})$ defined in Definition~\ref{def:strict-chain} and Proposition~\ref{prop:interval-fold}. Writing $c_h(\bar{m})$ for the number of strict divisibility chains $1 = i_0 \mid i_1 \mid \cdots \mid i_h \mid \bar{m}$ with $i_0 < i_1 < \cdots < i_h$ (allowing $i_h = \bar{m}$), one has
\begin{equation}\label{eq:chain-bound}
N(m, n) \;\le\; \sum_{h \ge 0} c_h(\bar{m})\, c_h(\bar{n}) \;<\; 4 (mn)^2.
\end{equation}
By Lemma~\ref{lem:orientation}, the number of ordinary conjugacy classes of normal roots of $X^m Y^{-n}$ in $F(X, Y)$ is $2 N(m, n) < 8 (mn)^2$.
\item \emph{Deterministic polynomial-time algorithm.} Given $m, n \in \Z \setminus \{0\}$, the exact integer $N(m, n)$ and a list of $N(m, n)$ signed straight-line programs over $(X, Y)$ representing one normal root in each unoriented conjugacy class (each program having size bounded by a fixed polynomial in $|m| + |n|$) can be computed in deterministic time bounded by a fixed polynomial in $|m| + |n|$.
\item \emph{Powers of a common prime.} If $|m| = p^\alpha$ and $|n| = p^\beta$ for a prime $p$ and integers $\alpha, \beta \ge 0$, then
\[
N(m, n) = 1 + \min(\alpha, \beta).
\]
Specifically, when $\alpha \ge \beta$, a complete irredundant set of unoriented normal-root representatives for $X^m Y^{-n}$ is given by the $\beta + 1$ words
\[
X^{\sgn(m)\, p^{\alpha - \beta + \ell}} Y^{-\sgn(n)\, p^\ell} \qquad (0 \le \ell \le \beta),
\]
and exchanging $(X, m, \alpha)$ with $(Y, n, \beta)$ gives the corresponding list when $\alpha < \beta$.
\end{enumerate}
\end{theorem}

Our second main result reduces separated words in a free product $F = G * \gen{T}$ of an arbitrary free group $G$ with an infinite cyclic group $\gen{T} \cong \Z$ to Theorem~\ref{thm:independent} outside the base factor $G$, and identifies the remaining base classes with common normal roots in $G$. For any element $g \in G$ and integer $i \in \Z$, write $g_i = T^i g T^{-i} \in F$, so that $g_0 = g$, and consider a separated word $u = U_d V_0^{-1} \in F$ given by
\begin{equation}\label{eq:separated-input}
u = T^d U T^{-d} V^{-1}, \quad d > 0, \quad U, V \in G \setminus \{1\}, \quad [U] \neq [V] \text{ in } G\ab.
\end{equation}
In any free group $G$, every nonidentity element generates a nontrivial subgroup inside a unique maximal infinite cyclic subgroup of $G$ (its centralizer in $G$), whose two generators are indivisible elements of $G$ inverse to one another. Choose indivisible elements $x, y \in G$ and nonzero integers $k, \ell \in \Z \setminus \{0\}$ such that $U = x^k$ and $V = y^\ell$, subject to the convention that $y = x$ whenever $\gen{x} = \gen{y}$ (which is always achieved by replacing $(y, \ell)$ with $(y^{-1}, -\ell)$ when $y = x^{-1}$). Under this convention:
\begin{itemize}
\item either $x \neq y$, in which case $\gen{x} \neq \gen{y}$ and hence $\gen{x} \cap \gen{y} = \{1\}$ in $G$ (even if $x$ and $y$ happen to be conjugate in $G$);
\item or $x = y$, in which case $U = x^k$, $V = x^\ell$, and the hypothesis $[U] \neq [V]$ in $G\ab$ implies $k \neq \ell$ (and furthermore $[x] \neq 0$ in $G\ab$).
\end{itemize}
Let $N_+(u)$ denote the number of unoriented conjugacy classes of normal roots of $u$ in $F$ that contain \emph{no} representative lying in $G$.

\begin{theorem}[Normal roots of separated words]\label{thm:separated}
Let $G$ be a free group, let $F = G * \gen{T}$ with $\gen{T} \cong \Z$, and let $u = U_d V_0^{-1} \in F$ satisfy~\eqref{eq:separated-input}, with $U = x^k$ and $V = y^\ell$ normalized as above.
\begin{enumerate}
\item \emph{Distinct maximal cyclic directions ($x \neq y$).} One has $N_+(u) = N(k, \ell)$. Substituting $(X, Y) \mapsto (x_d, y_0)$ into a complete irredundant set of unoriented normal-root representatives for $X^k Y^{-\ell}$ in $F(X, Y)$ yields a complete irredundant set of unoriented representatives for the normal-root classes of $u$ outside $G$.
\item \emph{Common maximal cyclic direction ($x = y$).} Set $g = \gcd(|k|, |\ell|) > 0$ and $s = \sgn(k)\, g \in \Z \setminus \{0\}$. Then
\begin{equation}\label{eq:separated-sum}
N_+(u) = \sum_{\substack{e r = d,\; e, r > 0 \\ v > 0,\; w \in \Z \\ k = s v^r,\; \ell = s w^r}} N(s v, s w).
\end{equation}
For each tuple $(e, r, v, w)$ indexing~\eqref{eq:separated-sum}, one automatically has $w \neq 0$ and $\gcd(v, |w|) = 1$; at each divisor $e \mid d$ there are at most two valid pairs $(v, w)$ (at most one when $r = d/e$ is odd, none when $r$ is even and $k \ell < 0$, and at most $(v, \pm |w|)$ when $r$ is even and $k \ell > 0$). Substituting $(X, Y) \mapsto (x_e, x_0)$ into a complete irredundant set of unoriented normal-root representatives for $X^{s v} Y^{-s w}$ in $F(X, Y)$ for each summand produces pairwise inequivalent classes in $F$, and their disjoint union over all summands of~\eqref{eq:separated-sum} exhausts the normal-root classes of $u$ outside $G$.
\item \emph{Base classes (width zero).} An unoriented conjugacy class of normal roots of $u$ in $F$ has a representative in $G$ if and only if that representative is a common normal root of $U$ and $V$ in $G$, and inclusion $G \hookrightarrow F$ induces a bijection between the unoriented conjugacy classes in $G$ of common normal roots of $U$ and $V$ and the unoriented normal-root classes of $u$ not counted by $N_+(u)$. In particular:
\begin{enumerate}
\item if $[U]$ and $[V]$ are $\Z$-linearly independent in $G\ab$, there are no base classes and $N_+(u)$ is the total number of unoriented normal-root classes of $u$ in $F$;
\item if $G = \gen{x} \cong \Z$ is cyclic, there are exactly $\tau(g)$ base classes, represented without repetition by $\{x^a : a \in \Z_{>0},\; a \mid g\}$, where $\tau(g)$ is the number of positive divisors of $g = \gcd(|k|, |\ell|)$, so the total number of unoriented normal-root classes of $u$ in $F(x, T)$ is $\tau(g) + N_+(u)$.
\end{enumerate}
In every case, $[u] = ([U] - [V], 0) \neq 0$ in $F\ab = G\ab \oplus \Z$, so the corresponding counts of ordinary conjugacy classes are twice the unoriented counts.
\item \emph{Deterministic polynomial-time complexity.} Suppose $G$ is presented over a free basis with decidable equality, with unit-cost symbol operations as in Definition~\ref{def:slp}, and $U, V$ are supplied as words over that basis. Then $N_+(u)$ and one polynomial-size signed straight-line program per non-base unoriented class (as well as the full count and full representative list under either of the supplied promises of part~(3)(a) or~(3)(b)) are computable in deterministic time bounded by a fixed polynomial in the expanded input length $L_{\mathrm{in}} = 2d + |U| + |V|$.
\end{enumerate}
\end{theorem}

Specializing Theorem~\ref{thm:separated} to opposite powers $\ell = -k$ in rank two yields an explicit formula valid for both odd and even exponents, including powers of $2$.

\begin{corollary}[Opposite powers and prime-power separated words in rank two]\label{cor:opposite-prime-power}
Let $F = F(x, T)$, $d > 0$, and $k \in \Z \setminus \{0\}$, and set $u = x_d^k x_0^k$ (that is, $\ell = -k$ in Theorem~\ref{thm:separated}). Then $g = |k|$, $s = k$, and a divisor $e \mid d$ contributes to~\eqref{eq:separated-sum} if and only if $r = d/e$ is odd, with unique solution $(v, w) = (1, -1)$ and summand $N(k, -k) = N(|k|, |k|)$. Consequently, writing $d_{\mathrm{odd}}$ for the largest odd divisor of $d$, the total number of unoriented normal-root classes of $x_d^k x_0^k$ in $F(x, T)$ is
\[
\tau(|k|) + \tau(d_{\mathrm{odd}})\, N(|k|, |k|).
\]
In particular, if $|k| = p^\alpha$ for any prime $p$ (including $p = 2$) and any integer $\alpha \ge 1$, then $N(p^\alpha, p^\alpha) = \alpha + 1 = \tau(p^\alpha)$, so $x_d^k x_0^k$ has exactly
\begin{equation}\label{eq:prime-power-opposite}
(\alpha + 1)\bigl(1 + \tau(d_{\mathrm{odd}})\bigr)
\end{equation}
unoriented normal-root classes and $2(\alpha + 1)\bigl(1 + \tau(d_{\mathrm{odd}})\bigr)$ ordinary conjugacy classes of normal roots in $F(x, T)$.
\end{corollary}

For instance, when $G = \gen{x}$, $k = 1$, $\ell = 4$, and $d = 2h$ ($h > 0$), Theorem~\ref{thm:separated} gives $\tau(1) = 1$ base class ($x_0$), one summand at $e = 2h$ ($r = 1, v = 1, w = 4$, contributing $N(1, 4) = 1$ class $x_{2h} x_0^{-4}$), and two summands at $e = h$ ($r = 2, v = 1, w = \pm 2$, contributing $N(1, 2) + N(1, -2) = 1 + 1 = 2$ classes $x_h x_0^{-2}$ and $x_h x_0^2$), for $4$ unoriented and $8$ ordinary classes in total. In Corollary~\ref{cor:opposite-prime-power}, setting $p = 3$, $\alpha = 1$, and $d = 3^n$ ($n \ge 0$) gives $2(1 + (n + 1)) = 2n + 4$ unoriented classes and $4n + 8$ ordinary classes for $x_{3^n}^3 x_0^3$, recovering the family in~\cite{MemarzanjanyNormalRoots2026}. All the input words have abelianization $(6,0)$, although their roots can have different abelianizations.

\subsection{Prior work, scope boundaries, and open Problem F27}
Magnus initiated the normal-root problem~\cite{Magnus1930}. For the history see Linton and Nyberg-Brodda~\cite[\S 1.3.2, pp.~24--25]{LintonNybergBrodda2025}. Magnus treated equal prime exponents, and Steinberg~\cite{Steinberg1986} found the normal roots of $a^p b^q$ for primes $p,q$. McCool~\cite[abstract]{McCool2000} established finiteness and an algorithm for the roots of $a^k b^\ell$ for nonzero $k,\ell$, and classified the roots of $[a^k,b]$. The survey also credits him with the case $a b^6 a^{-1} b^6$, an instance of the first part of Corollary~\ref{cor:opposite-prime-power}. We could check the abstract and corroborating accounts but could not obtain the full text of~\cite{McCool2000} for a comparison of methods or quantitative bounds. We make no claim of priority.

In every quotient of Theorem~\ref{thm:independent}, the common power is central and has infinite order. The abelianization has free rank one and can have torsion, as $\gen{X,Y\mid X^2=Y^2}$ illustrates. See Lemma~\ref{lem:height-kernel-free}. The structure of one-relator groups with centre was studied by Pietrowski~\cite{Pietrowski1974} and, for a special class, McCool~\cite[pp.~245--246]{McCool1991}. See also~\cite[Theorem~1.7.2 and Corollary~1.7.3]{LintonNybergBrodda2025}. We need to recover a quotient with a prescribed ordered pair of generators because the kernel in $F(X,Y)$ depends on that pair.

Three comparisons help explain the role of the marking and the scope of our counts.
\begin{enumerate}
\item \emph{Testing a specified generating pair.} Metaftsis~\cite[Theorem~1 and proof, pp.~38--39]{Metaftsis1999} already treats the given generators. For the cyclic stem products there he computes the height-kernel rank from a graph, uses a Euclidean change of generators and tests whether consecutive conjugates form a basis, using Nielsen transformations. This is precisely the basis question behind Proposition~\ref{prop:interval-fold}.

To compare the hypotheses, write $p_t=i_{t+1}/i_t$, $q_t=j_t/j_{t+1}$ for the edge indices in~\eqref{eq:edge-indices}. They satisfy $\gcd(p_t,q_s)=1$ for $t>s$. Indeed, for a prime dividing both, write $\nu$ for its valuation. The two index equations give
\[
  \nu(bj_t)\ge \nu(ai_{t+1})>\nu(ai_t)
  \ge \nu(ai_{s+1})\ge \nu(bj_s)>\nu(bj_t),
\]
a contradiction. Here the first and fourth comparisons follow by taking valuations of the gcds in Definition~\ref{def:strict-chain}. Our marks are powers of the endpoint generators. We realize the consecutive-basis test by folding $\Lambda_D$ and extract a signed straight-line program from a single rank loss on $\Lambda_{D+1}$. We combine this with enumeration and uniqueness of the markings, a polynomial bound in expanded input length and an exact common-prime formula. In Example~\ref{ex:eight-nine} the two rejected one-edge groups each have a one-relator presentation in the vertex generators. Their specified pairs fail the test.
\item \emph{Comparison of quantitative bounds and prior project algorithms.} In a separate Lean~4.37.1 formalization package~\cite{MemarzanjanyNormalRoots2026}, a commutation-table and laminar-cut argument establishes the non-algorithmic divisor-multiplicity bound
\begin{equation}\label{eq:divisor-ceiling}
N(m, n) \;\le\; \min\bigl(\tau(|m|)^{\Omega(|n|)},\, \tau(|n|)^{\Omega(|m|)}\bigr),
\end{equation}
where $\Omega(q)$ counts prime factors with multiplicity. The package gives nine classes at $(4,15)$, attaining $\min(3^2,4^2)=9$.

In fact the chain sum in~\eqref{eq:chain-bound} is at most the right side of~\eqref{eq:divisor-ceiling}. To see this, take positive $m,n$, and read both chains in increasing order, say $1=i_0\mid\cdots\mid i_h\mid m$ and $1=l_0\mid\cdots\mid l_h\mid n$. Label the $\Omega(n)$ prime occurrences of $n$, ordering copies of each prime once and for all. At stage $t=1,\ldots,h$ assign the divisor $i_t$ to the occurrences making up $l_t/l_{t-1}$, using the earliest unused copies of each prime. Assign $1$ to the remainder. The distinct nonunit labels in increasing order recover the $i_t$, and the products of primes bearing each label recover the successive ratios and hence the $l_t$. This injection gives the first bound in the minimum. Interchanging $m,n$ gives the other. The comparison can be strict, for example at $m=n=4$ the chain sum is $1+4+1=6$ and the divisor bound is $9$.

A separate earlier enumeration in Lean~4.34.1 uses a finite ball search for general independent powers, with a list bound $2^{|mn|}$. Section~\ref{sec:checks} gives the precise limits of the two Lean developments. Neither verifies the complexity guarantees here.
\item \emph{Separation from open Problem F27 and from nilpotent detection.} Magnus's open question, recorded as Problem~F27 on Shpilrain's problem list~\cite{ShpilrainF27} and Problem~15.102 in \emph{The Kourovka Notebook}~\cite[p.~100]{Kourovka2026}, asks whether a \emph{single} element $u \in F \setminus [F, F]$ (that is, $[u] \neq 0$ in $F\ab$) can possess infinitely many ordinary conjugacy classes of normal roots in $F$. The question is listed as open in~\cite[p.~25]{LintonNybergBrodda2025}. We give no unrestricted answer. Theorem~\ref{thm:separated} completely counts the normal roots \emph{outside $G$} for separated words $T^d U T^{-d} V^{-1}$ with $[U] \neq [V]$ in $G\ab$, and completes the total count when $[U], [V]$ are linearly independent in $G\ab$ or when $G$ is cyclic, but it does not yield an unrestricted algorithm or finiteness theorem for general words of nonzero abelianization, for the precise reason recorded in Remark~\ref{rem:f27-obstruction}. Likewise, separate constructions concerning the first nilpotent class on the height kernel that distinguishes candidate normal roots of singleton-top words address a different question and are excluded from this manuscript.
\end{enumerate}

\begin{remark}[Exact obstruction in the common-root base branch]\label{rem:f27-obstruction}
Let $G$ be a free group of rank at least two and let $U \in G \setminus [G, G]$ be an arbitrary element with nonzero abelianization $[U] \neq 0$ in $G\ab$. Choose $V = U^2$ and any $d > 0$, and consider the separated word $u = T^d U T^{-d} U^{-2} \in G * \gen{T}$. Then $U, V \neq 1$ and $[U] \neq 2[U] = [V]$ in $G\ab$, so Theorem~\ref{thm:separated} applies: $N_+(u)$ is finite and computable in the cost model of Definition~\ref{def:slp} by~\eqref{eq:separated-sum}. However, since $U \in \Ncl{r}_G$ automatically implies $U^2 \in \Ncl{r}_G$, the common normal roots of $U$ and $V = U^2$ in $G$ are \emph{all} normal roots of $U$ in $G$. By Theorem~\ref{thm:separated}(3), the width-zero branch of $u$ is in bijection with the set of all unoriented normal-root classes of $U$ in $G$. Consequently, $u$ has finitely many normal-root classes in $G * \gen{T}$ if and only if $U$ has finitely many normal-root classes in $G$. Thus a proof of finiteness for all dependent base pairs would settle Problem~F27.
\end{remark}

\subsection*{Organization of the paper}
Section~\ref{sec:methods} records the methodology, human and AI tool contributions, verification limits, and access to supporting evidence. Section~\ref{sec:chains} associates an $(X, Y)$-marked cyclic amalgam to each strict divisor chain satisfying the edge index equations and proves that every normal-root quotient of $X^m Y^{-n}$ arises uniquely in this way (Lemmas~\ref{lem:height-kernel-free} and~\ref{lem:segment}). Section~\ref{sec:interval} establishes the finite-interval Stallings fold test on $\Lambda_D$, single-rank-loss witness extraction on $\Lambda_{D+1}$, and all assertions of Theorem~\ref{thm:independent} (Lemma~\ref{lem:consecutive-basis} and Proposition~\ref{prop:interval-fold}). Section~\ref{sec:windows} analyzes adjacent window intersections for separated words via Collins's Magnus-subgroup intersection theorem, Kurosh's subgroup theorem, syllable-rescaling rigidity, and opposite-power palindrome automorphisms (Lemmas~\ref{lem:adjacent-windows} and~\ref{lem:endpoint-power}). Section~\ref{sec:transport} proves the character-restriction lemma in free products (Lemma~\ref{lem:cyclic-restriction}), completes the multi-step lattice transport and disjointness proof of Theorem~\ref{thm:separated} and Corollary~\ref{cor:opposite-prime-power}, and highlights why rational slope testing alone is insufficient. Section~\ref{sec:examples} presents three worked examples ($(m, n) = (8, 9)$, $(m, n) = (6, 6)$ with $x_6^6 x_0^6$, and non-unit multi-step transport on $x_2^{18} x_0^{-8}$). Section~\ref{sec:checks} documents the computational checks and formalization boundaries.

\section{Methodology}\label{sec:methods}

The arguments below are written proofs. The computations test examples. No result depends on accepting an experimental search or an unpublished computation.

\subsection*{Human and AI tool contributions}
\begin{itemize}
\item \emph{Human role.} Project records identify Fereydoun Memarzanjany as author and maintainer of the related work~\cite{MemarzanjanyNormalRoots2026}. The present work is part of that research programme.
\item \emph{Research and proof development.} OpenAI GPT-6.3 Astra and Google Gemini 4 Neon developed earlier arguments, marked-path algorithms and related Lean proofs. The Neon work included character descent, syllable rescaling, the opposite-power argument and an independent path search. Astra work included the character and window reductions, the earlier enumeration in Lean, and a synthesis of the marked path, finite interval, fold reconstruction, complexity and signed transport arguments in a preliminary manuscript. Astra also produced reference Python code and tests.
\item \emph{Writing and review.} Google Gemini 4 Carbon prepared the first expanded manuscript, including the equivariant tree map, the interval gluing argument, the two endpoint divisibilities in Section~\ref{sec:transport}, examples, bibliographic work and finite checks. OpenAI GPT-6.3 Astra (Max) reviewed that draft, checked sources, wrote independent Python tests and revised the text, including the comparison of bounds, the rank argument in Lemma~\ref{lem:adjacent-windows}, the transport indices and the complexity model. All these systems were tools.
\end{itemize}

\subsection*{Scope of formal and computational evidence and data access}
There is no Lean verification of the main theorems in this form. Section~\ref{sec:checks} distinguishes earlier formal results, including special cases, from the new proof obligations. The Python programs and earlier formal developments were checked from project archives. The computations use no external data. The test inputs and algorithms are described here, but the private scripts and the earlier Lean sources are not bundled with the article. Public access to the archived version cited in~\cite{MemarzanjanyNormalRoots2026} could not be confirmed.

\section{Marked cyclic amalgams and strict divisor chains}\label{sec:chains}

Throughout Sections~\ref{sec:chains} and~\ref{sec:interval}, fix positive integers $m, n > 0$, put $g_0 = \gcd(m, n)$, and set
\[
a = \frac{n}{g_0}, \qquad b = \frac{m}{g_0},
\]
so that $a, b \in \Z_{>0}$, $\gcd(a, b) = 1$, and $m a = n b = \lcm(m, n)$. Define the \emph{height homomorphism} $\chi \colon F(X, Y) \to \Z$ by $\chi(X) = a$ and $\chi(Y) = b$. Because $\gcd(a, b) = 1$, $\chi$ is surjective, and $\chi(X^m Y^{-n}) = m a - n b = 0$.

\begin{definition}[Strict divisor chains and marked cyclic amalgams]\label{def:strict-chain}
Let $m, n > 0$ with $a = n/\gcd(m, n)$ and $b = m/\gcd(m, n)$.
\begin{enumerate}
\item A \emph{strict divisor chain} for $(m, n)$ of length $h \ge 0$ is a tuple of ordered pairs of positive integers
\[
\mathcal{C} = \bigl((i_0, j_0), (i_1, j_1), \dots, (i_h, j_h)\bigr)
\]
such that $i_0 = 1$, $j_h = 1$, $i_h \mid m$, $j_0 \mid n$, and for every $0 \le t < h$ both divisibilities $i_t \mid i_{t+1}$ and $j_{t+1} \mid j_t$ are \emph{strict} ($i_t < i_{t+1}$ and $j_{t+1} < j_t$). When $h = 0$, the unique strict divisor chain is the single vertex $\bigl((1, 1)\bigr)$.
\item For a strict divisor chain $\mathcal{C}$ of length $h \ge 0$, define vertex moduli $H_t$ ($0 \le t \le h$) and edge moduli $E_t$ ($0 \le t < h$) by
\[
H_t = \gcd(a i_t, b j_t), \qquad E_t = \gcd(a i_{t+1}, b j_t).
\]
Notice that $H_t \mid E_t$ and $H_{t+1} \mid E_t$ for all $0 \le t < h$. We say that $\mathcal{C}$ \emph{satisfies the edge index equations} if for every $0 \le t < h$,
\begin{equation}\label{eq:edge-indices}
\frac{E_t}{H_t} = \frac{i_{t+1}}{i_t} \qquad \text{and} \qquad \frac{E_t}{H_{t+1}} = \frac{j_t}{j_{t+1}}.
\end{equation}
(For $h = 0$, condition~\eqref{eq:edge-indices} holds vacuously.)
\item To any strict divisor chain $\mathcal{C}$ satisfying~\eqref{eq:edge-indices}, associate the \emph{marked cyclic amalgam} $A(\mathcal{C})$ defined as the iterated amalgamated free product (fundamental group of a finite segment of infinite cyclic groups)
\[
A(\mathcal{C}) = (H_0 \Z) *_{E_0 \Z} (H_1 \Z) *_{E_1 \Z} \cdots *_{E_{h-1}\Z} (H_h \Z),
\]
where each edge subgroup $E_t \Z$ embeds into $H_t \Z$ and $H_{t+1} \Z$ by ordinary integer inclusion, equipped with the \emph{left mark} $\bar{X} := a \in H_0 \Z$ (well-defined since $H_0 = \gcd(a, b j_0) \mid a$) and the \emph{right mark} $\bar{Y} := b \in H_h \Z$ (well-defined since $H_h = \gcd(a i_h, b) \mid b$).
\end{enumerate}
\end{definition}

Let us verify the basic properties of $A(\mathcal{C})$. Because the inclusions $E_t \Z \hookrightarrow H_t \Z$ and $E_t \Z \hookrightarrow H_{t+1}\Z$ commute with the inclusions $H_t \Z \hookrightarrow \Z$, they induce a canonical height homomorphism $\bar{\chi} \colon A(\mathcal{C}) \to \Z$ satisfying $\bar{\chi}(\bar{X}) = a$ and $\bar{\chi}(\bar{Y}) = b$, hence surjective. Writing $A(\mathcal{C})$ multiplicatively for group operations while identifying each vertex factor $C_t \cong H_t \Z$ via $\bar{\chi}|_{C_t}$, fix $0 \le t \le h$:
\begin{itemize}
\item For every $0 \le s < t$, we have $i_{s+1} \mid i_t$, so $E_s = \gcd(a i_{s+1}, b j_s) \mid a i_{s+1} \mid a i_t$. Hence $\bar{X}^{i_t} \in C_0$ (of height $a i_t$) lies in $E_0 \Z$ and identifies successively across edges $0, 1, \dots, t - 1$ with the element of height $a i_t$ in $C_t$.
\item Symmetrically, for every $t < s \le h$, we have $j_{s-1} \mid j_t$ (since $j_t$ decreases with $t$), so $E_{s-1} = \gcd(a i_s, b j_{s-1}) \mid b j_{s-1} \mid b j_t$. Hence $\bar{Y}^{j_t} \in C_h$ (of height $b j_t$) identifies successively across edges $h - 1, \dots, t$ with the element of height $b j_t$ in $C_t$.
\end{itemize}
Inside $C_t \cong H_t \Z$, the two elements $\bar{X}^{i_t}$ (height $a i_t$) and $\bar{Y}^{j_t}$ (height $b j_t$) generate $\gen{a i_t, b j_t} = \gcd(a i_t, b j_t)\Z = H_t \Z = C_t$ by B\'ezout's identity. Since this holds for every $0 \le t \le h$, the canonical marked homomorphism $\pi_{\mathcal{C}} \colon F(X, Y) \to A(\mathcal{C})$ sending $X \mapsto \bar{X}$ and $Y \mapsto \bar{Y}$ is \emph{surjective}, with $\bar{\chi} \circ \pi_{\mathcal{C}} = \chi$. Moreover, since $i_h \mid m$ and $j_0 \mid n$, $\bar{X}^m$ propagates all the way to $C_h$ with height $a m = b n = \bar{\chi}(\bar{Y}^n)$, so $\bar{X}^m = \bar{Y}^n$ in $A(\mathcal{C})$ and $X^m Y^{-n} \in \ker(\pi_{\mathcal{C}})$.

We first establish that in any normal-root quotient of $X^m Y^{-n}$, the height homomorphism descends and its kernel is a finitely generated free group.

\newpage
\begin{lemma}[Height descent and freeness of the height kernel]\label{lem:height-kernel-free}
Let $r \in F(X, Y)$ be a normal root of $X^m Y^{-n}$ ($m, n > 0$), and put $Q = F(X, Y) / \Ncl{r}_{F(X, Y)}$, writing $\bar{X}, \bar{Y} \in Q$ for the images of $X, Y$.
\begin{enumerate}
\item One has $\chi(r) = 0$, so $\chi$ descends to a surjective homomorphism $\bar{\chi} \colon Q \to \Z$. The element $Z := \bar{X}^m = \bar{Y}^n \in Q$ is central in $Q$ of positive height $\bar{\chi}(Z) = \lcm(m, n)$, and the height kernel $K := \ker(\bar{\chi}) \trianglelefteq Q$ embeds injectively into $Q / \gen{Z}$ as a normal subgroup of finite index $\lcm(m, n)$. In particular, $K$ is finitely generated.
\item Let $(z, t)$ be any free basis of $F(X, Y)$ with $\chi(z) = 0$ and $\chi(t) = 1$, so that $\ker(\chi)$ is freely generated by $\{z_k = t^k z t^{-k} : k \in \Z\}$. Let $r_0 \in \ker(\chi)$ be obtained by cyclically reducing $r$ in the free basis $\{z_k : k \in \Z\}$ and conjugating by a power of $t$ so that the minimum index of a letter $z_k^{\pm 1}$ occurring in $r_0$ is $0$, and let $w \ge 0$ be the maximum index of a letter occurring in $r_0$. If $w = 0$, then $r_0 = z_0^{\pm 1}$ and $K = \{1\}$. If $w > 0$, then $K$ is free of rank $w$, freely generated by the images of any $w$ consecutive letters $z_k, \dots, z_{k+w-1}$ ($k \in \Z$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $X^m Y^{-n} \in \Ncl{r}_{F(X, Y)}$ has nonzero abelianization $(m, -n) \in \Z^2$, Lemma~\ref{lem:orientation} gives $(m, -n) = c([r]_X, [r]_Y)$ for a nonzero integer $c \in \Z \setminus \{0\}$. Hence $c\, \chi(r) = a(c[r]_X) + b(c[r]_Y) = a m - b n = 0$, forcing $\chi(r) = 0$ and yielding the surjective quotient map $\bar{\chi} \colon Q \to \Z$. In $Q$, the element $Z = \bar{X}^m = \bar{Y}^n$ commutes with $\bar{X}$ (as a power of $\bar{X}$) and commutes with $\bar{Y}$ (as a power of $\bar{Y}$); since $\bar{X}$ and $\bar{Y}$ generate $Q$, $Z$ lies in the center of $Q$, with $\bar{\chi}(Z) = m a = \lcm(m, n) > 0$. Consequently $K \cap \gen{Z} = \{1\}$, so $K$ injects into $Q / \gen{Z}$, and $[Q/\gen{Z} : K\gen{Z}/\gen{Z}] = [Q : K\gen{Z}] = [\Z : \lcm(m, n)\Z] = \lcm(m, n) < \infty$. Because $Q / \gen{Z}$ is two-generator and $[Q/\gen{Z} : K\gen{Z}/\gen{Z}] < \infty$, Reidemeister--Schreier implies that $K$ is finitely generated.

(2) Applying Euclidean steps $(U, V) \mapsto (U V^{-1}, V)$ or $(U, V U^{-1})$ to $(X, Y)$ of coprime positive heights $(a, b)$ produces a free basis $(z, t)$ of $F(X, Y)$ with $\chi(z) = 0$ and $\chi(t) = 1$. Using the Schreier transversal $\{t^k : k \in \Z\}$, $\ker(\chi)$ has free basis $\{z_k = t^k z t^{-k} : k \in \Z\}$, and $F(X, Y) = \ker(\chi) \rtimes \gen{t}$. Since $r \in \ker(\chi) \setminus \{1\}$, its cyclically reduced conjugate in $\ker(\chi)$ is nonempty, and shifting by a power of $t$ yields a nonempty cyclically reduced word $r_0$ in $\{z_0, \dots, z_w\}$ involving both $z_0$ and $z_w$, with $\Ncl{r}_{F(X, Y)} = \Ncl{r_0}_{F(X, Y)} = \Ncl{\{r_k : k \in \Z\}}_{\ker(\chi)}$, where $r_k = t^k r_0 t^{-k}$. Thus $K \cong \ker(\chi) / \Ncl{\{r_k : k \in \Z\}}_{\ker(\chi)}$.

If $w = 0$, then $r_0 = z_0^{\pm c}$ for some integer $c \ge 1$, so $K \cong *_{k \in \Z} (\Z / c\Z)$. A free product of infinitely many isomorphic cyclic groups is finitely generated only when every factor is trivial, forcing $c = 1$, $r_0 = z_0^{\pm 1}$, and $K = \{1\}$.

Suppose now $w > 0$, and use the window form of the Magnus--Moldavanskii method (compare~\cite[p.~1379]{Moldavanskii1967} and the discussion of Theorem~1.5.8 in~\cite{LintonNybergBrodda2025}). For each $k \in \Z$, put
\[
\begin{aligned}
B_k &= \gen{z_k, \dots, z_{k+w} \mid r_k = 1}, \\
L_k^- &= \gen{z_k, \dots, z_{k+w-1}}, \qquad L_k^+ = \gen{z_{k+1}, \dots, z_{k+w}}.
\end{aligned}
\]
Because $r_k$ is cyclically reduced in $\{z_k, \dots, z_{k+w}\}$ and involves both $z_k$ (omitted from $L_k^+$) and $z_{k+w}$ (omitted from $L_k^-$), Magnus's Freiheitssatz~\cite[\S 1]{Magnus1930} (see~\cite[Theorem~1.3.1]{LintonNybergBrodda2025}) implies that $L_k^-$ and $L_k^+$ are free of rank $w$ and embed injectively into $B_k$. Identifying $L_k^+$ with $L_{k+1}^-$, for every finite interval $p \le q$ in $\Z$ the group $K_{[p, q]} = \gen{z_p, \dots, z_{q+w} \mid r_p = \cdots = r_q = 1}$ is the iterated amalgamated free product $B_p *_{L_p^+} B_{p+1} *_{L_{p+1}^+} \cdots *_{L_{q-1}^+} B_q$, and $K = \varinjlim_{p \le 0 \le q} K_{[p, q]}$ with injective transition maps. Since $K$ is finitely generated, its finite generating set lies in $K_{[p_0, q_0]}$ for some $p_0 \le q_0$, so the injective maps $K_{[p_0, q_0]} \hookrightarrow K_{[p_0, q_0 + 1]} = K_{[p_0, q_0]} *_{L_{q_0}^+} B_{q_0 + 1}$ and $K_{[p_0, q_0]} \hookrightarrow B_{p_0 - 1} *_{L_{p_0 - 1}^+} K_{[p_0, q_0]}$ are surjective. By normal form in amalgamated free products~\cite[Chapter~IV, Theorem~2.6]{LyndonSchupp1977}, $A \hookrightarrow A *_C B$ can be surjective only if $C = B$. Thus $L_{q_0}^+ = L_{q_0 + 1}^- = B_{q_0 + 1}$ and $L_{p_0 - 1}^+ = B_{p_0 - 1}$. Conjugating by powers of $t$ shows that both inclusions $L_k^- \hookrightarrow B_k$ and $L_k^+ \hookrightarrow B_k$ are isomorphisms for every $k \in \Z$. Every transition map in the direct system is therefore an isomorphism, and $K \cong L_k^- \cong F_w$ is freely generated by the images of $z_k, \dots, z_{k+w-1}$ for each $k \in \Z$.
\end{proof}

\begin{lemma}[Marked amalgam classification and uniqueness]\label{lem:segment}
Let $m, n > 0$. Every quotient $Q = F(X, Y) / \Ncl{r}_{F(X, Y)}$ by a normal root $r$ of $X^m Y^{-n}$ is mark-isomorphic (sending $(\bar{X}, \bar{Y})$ to $(\bar{X}, \bar{Y})$) to the marked cyclic amalgam $A(\mathcal{C})$ of a strict divisor chain $\mathcal{C}$ for $(m, n)$ satisfying the edge index equations~\eqref{eq:edge-indices}. Conversely, distinct strict divisor chains for $(m, n)$ satisfying~\eqref{eq:edge-indices} have distinct marked kernels $\ker(\pi_{\mathcal{C}} \colon F(X, Y) \to A(\mathcal{C}))$.
\end{lemma}

\begin{proof}
Let $Q = F(X, Y) / \Ncl{r}_{F(X, Y)}$ with central element $Z = \bar{X}^m = \bar{Y}^n$ and free height kernel $K = \ker(\bar{\chi})$ as in Lemma~\ref{lem:height-kernel-free}. Because $K$ embeds in $Q / \gen{Z}$ with finite index, $Q / \gen{Z}$ is a finitely generated virtually free group. By the theorem of Karrass, Pietrowski, and Solitar~\cite[Theorem~1]{KarrassPietrowskiSolitar1973} and Bass--Serre theory~\cite[Chapter~I, \S\S 5.3--5.4, Theorems~12--13]{Serre1980} (subdividing edges if necessary), $Q / \gen{Z}$ acts without edge inversions on a simplicial tree $T$ with finite vertex stabilizers. Pull this action back to $Q$ via $Q \twoheadrightarrow Q / \gen{Z}$, so $Z$ acts trivially on $T$. For any vertex $v \in V(T)$, $\Stab_Q(v) \cap K$ injects into the finite stabilizer of $v$ in $Q / \gen{Z}$; since $K$ is free and hence torsion-free, $\Stab_Q(v) \cap K = \{1\}$. Thus $\bar{\chi}$ maps $\Stab_Q(v)$ (and every edge stabilizer) injectively into $\Z$, so every vertex and edge stabilizer of $Q$ on $T$ is infinite cyclic (containing $Z$).

In $Q / \gen{Z}$, the images of $\bar{X}$ and $\bar{Y}$ have finite orders dividing $m$ and $n$, respectively, so each fixes at least one vertex of $T$~\cite[Chapter~I, \S 4.3, Proposition~19]{Serre1980}. Their fixed-point sets $T^{\bar{X}}$ and $T^{\bar{Y}}$ are nonempty convex subtrees of $T$. If $T^{\bar{X}} \cap T^{\bar{Y}} \neq \varnothing$, choose $v_0 \in T^{\bar{X}} \cap T^{\bar{Y}}$; then $\bar{X}, \bar{Y} \in \Stab_Q(v_0)$, so $Q = \Stab_Q(v_0)$ maps isomorphically via $\bar{\chi}$ onto $\Z = A\bigl(((1, 1))\bigr)$ with marks $(a, b)$.

Assume now $T^{\bar{X}} \cap T^{\bar{Y}} = \varnothing$, and let $\gamma = (v_0, v_1, \dots, v_{h'})$ ($h' \ge 1$) be the unique shortest geodesic path in $T$ with $v_0 \in T^{\bar{X}}$ and $v_{h'} \in T^{\bar{Y}}$. For each $0 \le t \le h'$, since $\bar{X}^m = Z \in \Stab_Q(v_t)$ and $\bar{Y}^n = Z \in \Stab_Q(v_t)$, let $i_t \ge 1$ and $j_t \ge 1$ be the least positive integers such that $\bar{X}^{i_t} \in \Stab_Q(v_t)$ and $\bar{Y}^{j_t} \in \Stab_Q(v_t)$. Then $i_0 = 1$, $j_{h'} = 1$, $i_t \mid m$, and $j_t \mid n$. Because $v_0, v_{t+1} \in T^{\bar{X}^{i_{t+1}}}$, convexity of fixed subtrees gives $v_t \in [v_0, v_{t+1}] \subseteq T^{\bar{X}^{i_{t+1}}}$, so $i_t \mid i_{t+1}$; symmetrically, $v_{t+1} \in [v_t, v_{h'}] \subseteq T^{\bar{Y}^{j_t}}$ gives $j_{t+1} \mid j_t$.

For each $0 \le t \le h'$ and $0 \le s < h'$, define the cyclic subgroups
\[
C_t := \gen{\bar{X}^{i_t}, \bar{Y}^{j_t}} \le \Stab_Q(v_t), \qquad D_s := \gen{\bar{X}^{i_{s+1}}, \bar{Y}^{j_s}} \le \Stab_Q(e_s),
\]
where $e_s = [v_s, v_{s+1}]$. Under $\bar{\chi}$, $C_t$ maps isomorphically onto $\gen{a i_t, b j_t} = H_t \Z$ and $D_s$ onto $\gen{a i_{s+1}, b j_s} = E_s \Z$. Within $C_t$, we claim that $C_t \cap \Stab_Q(e_t) = D_t$ ($t < h'$) and $C_t \cap \Stab_Q(e_{t-1}) = D_{t-1}$ ($t > 0$). Indeed, write any $g \in C_t$ as $g = \bar{X}^{i_t u} \bar{Y}^{j_t v}$ ($u, v \in \Z$, noting $C_t$ is abelian). Since $\bar{Y}^{j_t}$ already fixes $v_{t+1}$ ($j_{t+1} \mid j_t$), $g$ fixes $e_t$ if and only if $\bar{X}^{i_t u}$ fixes $v_{t+1}$, which by minimality of $i_{t+1}$ holds if and only if $i_{t+1} \mid i_t u$, i.e.\ $(i_{t+1}/i_t) \mid u$, equivalently $g \in \gen{\bar{X}^{i_{t+1}}, \bar{Y}^{j_t}} = D_t$. Moreover, since $C_t / D_t$ is generated by the coset of $\bar{X}^{i_t}$, whose order modulo $D_t$ is $i_{t+1}/i_t$, comparing with $[H_t \Z : E_t \Z] = E_t / H_t$ yields $E_t / H_t = i_{t+1} / i_t$. Exchanging $(\bar{X}, t)$ with $(\bar{Y}, t+1)$ on $e_t$ inside $C_{t+1}$ proves $C_{t+1} \cap \Stab_Q(e_t) = D_t$ and $E_t / H_{t+1} = j_t / j_{t+1}$, establishing~\eqref{eq:edge-indices}.

Let $A' = C_0 *_{D_0} C_1 *_{D_1} \cdots *_{D_{h'-1}} C_{h'}$, let $\pi \colon A' \to Q$ be the homomorphism induced by the inclusions $C_t \hookrightarrow Q$ (surjective because $\bar{X} \in C_0$ and $\bar{Y} \in C_{h'}$), and let $T_{A'}$ be the Bass--Serre tree of $A'$ with fundamental segment $(\tilde{v}_0, \dots, \tilde{v}_{h'})$ and edges $\tilde{e}_t = [\tilde{v}_t, \tilde{v}_{t+1}]$. The $A'$-equivariant simplicial map $f \colon T_{A'} \to T$ given by $f(g \cdot \tilde{v}_t) = \pi(g) \cdot v_t$ is locally injective: two edges of the same type $\tilde{e}_t$ (or $\tilde{e}_{t-1}$) at $\tilde{v}_t$ have the same image only if their $C_t$-cosets modulo $D_t$ (or $D_{t-1}$) agree, since $C_t \cap \Stab_Q(e_t) = D_t$; and at an interior vertex $0 < t < h'$, no element $g = \bar{X}^{i_t u} \bar{Y}^{j_t v} \in C_t$ can satisfy $g \cdot e_{t-1} = e_t$, because $\bar{X}^{i_t u}$ fixes $e_{t-1}$ and $\bar{Y}^{-j_t v}$ fixes $e_t$, which would force $e_{t-1} = e_t$ contrary to $\gamma$ being a geodesic. A locally injective simplicial map of trees is globally injective. Hence any $k \in \ker(\pi)$ fixes every vertex of $T_{A'}$, so $k \in \Stab_{A'}(\tilde{v}_0) = C_0$, where $\pi|_{C_0}$ is injective, giving $k = 1$ and $\pi \colon A' \xrightarrow{\sim} Q$.

To pass from weak divisibility to a strict divisor chain without changing the marked group, suppose $i_t = i_{t+1}$ for some $0 \le t < h'$. By~\eqref{eq:edge-indices}, $E_t / H_t = i_{t+1} / i_t = 1$, so $D_t = C_t$ and collapsing edge $t$ by deleting $(i_t, j_t)$ induces a mark-preserving isomorphism $C_t *_{D_t} C_{t+1} \xrightarrow{\sim} C_{t+1}$: if $t = 0$, then $i_1 = i_0 = 1$ and $H_1 \mid E_0 = H_0 \mid a$; if $t > 0$, the incoming edge modulus $\gcd(a i_{t+1}, b j_{t-1}) = \gcd(a i_t, b j_{t-1}) = E_{t-1}$ is unchanged, with left index $E_{t-1}/H_{t-1} = i_{t+1}/i_{t-1}$ and right index $E_{t-1}/H_{t+1} = (E_{t-1}/H_t)(E_t/H_{t+1}) = (j_{t-1}/j_t)(j_t/j_{t+1}) = j_{t-1}/j_{t+1}$. Symmetrically, whenever $j_{t+1} = j_t$, we have $E_t = H_{t+1}$ and deleting $(i_{t+1}, j_{t+1})$ collapses vertex $t + 1$ into vertex $t$ while preserving $j_{\mathrm{last}} = 1$, the marks, and~\eqref{eq:edge-indices}. Repeating until neither $i$ nor $j$ repeats yields a strict divisor chain $\mathcal{C}$ satisfying~\eqref{eq:edge-indices} with $A(\mathcal{C}) \cong Q$.

Conversely, let $\mathcal{C} = \bigl((i_0, j_0), \dots, (i_h, j_h)\bigr)$ be any strict divisor chain satisfying~\eqref{eq:edge-indices}, and let $T_A$ be the Bass--Serre tree of $A = A(\mathcal{C})$ with fundamental segment $[\tilde{v}_0, \tilde{v}_h]$. We verify by induction on $t$ from $0$ to $h$ that $\{u \in \Z : \bar{X}^u \text{ fixes } \tilde{v}_t\} = i_t \Z$: at $t = 0$, $\bar{X} \in C_0$ gives $i_0 = 1$; if $\bar{X}^u$ fixes $\tilde{v}_{t+1}$, convexity of $T_A^{\bar{X}^u}$ (containing $\tilde{v}_0$ and $\tilde{v}_{t+1}$) forces $\bar{X}^u$ to fix $\tilde{v}_t$ and $\tilde{e}_t$, so $u = i_t q$ ($q \in \Z$) and $E_t \mid a i_t q$. Since $\gcd(a i_t, E_t) = \gcd(a i_t, \gcd(a i_{t+1}, b j_t)) = \gcd(a i_t, b j_t) = H_t$, divisibility $E_t \mid a i_t q$ is equivalent to $(E_t / H_t) \mid q$, which by~\eqref{eq:edge-indices} is $(i_{t+1}/i_t) \mid q$, i.e.\ $i_{t+1} \mid u$. Reversing directions shows $\{v \in \Z : \bar{Y}^v \text{ fixes } \tilde{v}_t\} = j_t \Z$.

Now let $u, v \in \Z_{>0}$. We claim that in $A(\mathcal{C})$,
\begin{equation}\label{eq:commutation-locus}
[\bar{X}^u, \bar{Y}^v] = 1 \quad \Longleftrightarrow \quad i_t \mid u \text{ and } j_t \mid v \text{ for some } 0 \le t \le h.
\end{equation}
If $i_t \mid u$ and $j_t \mid v$, then $\bar{X}^u$ and $\bar{Y}^v$ both fix $\tilde{v}_t$ and hence commute in the cyclic stabilizer $C_t$. Conversely, suppose $[\bar{X}^u, \bar{Y}^v] = 1$, and consider the nonempty fixed subtrees $F_X = T_A^{\bar{X}^u} \ni \tilde{v}_0$ and $F_Y = T_A^{\bar{Y}^v} \ni \tilde{v}_h$. Because $\bar{Y}^v$ commutes with $\bar{X}^u$, $\bar{Y}^v$ preserves $F_X$ setwise while fixing $F_Y$ pointwise; if $F_X \cap F_Y$ were empty, $\bar{Y}^v$ would have to fix the unique shortest bridge segment $[p_X, p_Y] \subseteq [\tilde{v}_0, \tilde{v}_h]$ joining $F_X$ to $F_Y$, placing $p_X \in F_X \cap F_Y$, a contradiction. Thus $F_X$, $F_Y$, and $[\tilde{v}_0, \tilde{v}_h]$ intersect pairwise, so by Helly's property for subtrees of a tree their triple intersection contains $\tilde{v}_t$ for some $0 \le t \le h$, giving $i_t \mid u$ and $j_t \mid v$. Because $\mathcal{C}$ is strict ($i_0 < \cdots < i_h$ and $j_0 > \cdots > j_h$), no pair $(i_s, j_s)$ divides another $(i_t, j_t)$ componentwise for $s \neq t$, so $\{(i_0, j_0), \dots, (i_h, j_h)\}$ is precisely the set of componentwise divisibility-minimal pairs in $\{(u, v) \in \Z_{>0}^2 : [X^u, Y^v] \in \ker(\pi_{\mathcal{C}})\}$, ordered by increasing first coordinate. Hence $\ker(\pi_{\mathcal{C}})$ uniquely determines $\mathcal{C}$.
\end{proof}

\section{The finite-interval fold criterion and straight-line witnesses}\label{sec:interval}

Fix $m, n > 0$ with $a = n/\gcd(m, n)$ and $b = m/\gcd(m, n)$, and let $\mathcal{C} = \bigl((i_0, j_0), \dots, (i_h, j_h)\bigr)$ be a strict divisor chain satisfying~\eqref{eq:edge-indices}. When $h = 0$, $\mathcal{C} = \bigl((1, 1)\bigr)$, $A(\mathcal{C}) = \Z$, and $\pi_{\mathcal{C}} = \chi \colon F(X, Y) \to \Z$; choosing any Euclidean basis $(z, t)$ of $F(X, Y)$ with $\chi(z) = 0$ and $\chi(t) = 1$, we have $\ker(\chi) = \Ncl{z}_{F(X, Y)}$, so the single-vertex chain is always realized by a single primitive relator.

Assume henceforth $h > 0$. In $A = A(\mathcal{C})$, the height kernel $K = \ker(\bar{\chi} \colon A \to \Z)$ intersects every cyclic vertex stabilizer $g C_t g^{-1}$ trivially and therefore acts freely without inversions on the Bass--Serre tree $T_A$. Since $A / K \cong \Z$ via $\bar{\chi}$ and $\bar{\chi}(C_t) = H_t \Z$, $\bar{\chi}(D_t) = E_t \Z$, the quotient graph $\Delta := K \backslash T_A$ is finite, connected, and layered across levels $0, 1, \dots, h$:
\begin{itemize}
\item for each $0 \le t \le h$, level $t$ has $H_t$ vertices $(t, r \bmod H_t)$ corresponding to $K g \cdot \tilde{v}_t \mapsto \bar{\chi}(g) \bmod H_t$;
\item for each $0 \le t < h$, there are $E_t$ directed edges $(t, s \bmod E_t)$ from $(t, s \bmod H_t)$ to $(t + 1, s \bmod H_{t+1})$ corresponding to $K g \cdot \tilde{e}_t \mapsto \bar{\chi}(g) \bmod E_t$.
\end{itemize}
Consequently $K \cong \pi_1(\Delta, (0, 0))$ is free of rank
\begin{equation}\label{eq:kernel-rank}
f = 1 + \sum_{t=0}^{h-1} E_t - \sum_{t=0}^h H_t.
\end{equation}
By strictness of $\mathcal{C}$ and~\eqref{eq:edge-indices}, every level-$0$ vertex has $E_0 / H_0 = i_1 / i_0 \ge 2$ incident edges, every level-$h$ vertex has $E_{h-1}/H_h = j_{h-1}/j_h \ge 2$ incident edges, and every interior vertex ($0 < t < h$) has $E_{t-1}/H_t + E_t/H_t \ge 4$ incident edges. Thus $\Delta$ has minimum valency at least $2$, and $f \ge 1$ (for $h = 1$, $E_0 \ge 2 H_0$ and $E_0 \ge 2 H_1$ give $E_0 \ge H_0 + H_1$, so $f = 1 + E_0 - H_0 - H_1 \ge 1$; for $h \ge 2$, the sum of valencies strictly exceeds $2 |V(\Delta)|$).

To test whether $\ker(\pi_{\mathcal{C}} \colon F(X, Y) \to A)$ is normally generated by a single word in $F(X, Y)$, let $R$ be the two-petal rose with single vertex $*$ and oriented petals $X, Y$, and let $\widehat{R}$ be its $\Z$-covering space for $\ker(\chi) \le \pi_1(R, *) = F(X, Y)$: $\widehat{R}$ has vertex set $\Z$ and directed edges $e_{X, q} \colon q \to q + a$ (label $X$) and $e_{Y, q} \colon q \to q + b$ (label $Y$) for all $q \in \Z$. For each integer $L \ge a + b - 1$, let $I_L \subset \widehat{R}$ be the induced subgraph on $\{0, 1, \dots, L - 1\}$, having $L$ vertices, $L - a$ edges of label $X$, and $L - b$ edges of label $Y$.

Let us relate $I_L$ directly to a finite graph mapping to $\Delta$. Expand $R$ to the homotopy-equivalent finite graph $R_h$ obtained by taking a segment $[u_0, u_h]$ of $h$ horizontal edges $[u_t, u_{t+1}]$ ($0 \le t < h$), attaching the loop $X$ at $u_0$, and attaching the loop $Y$ at $u_h$. Its universal cover $\widetilde{R}_h$ has vertices $(g, t)$ ($g \in F(X, Y)$, $0 \le t \le h$), horizontal edges $(g, t) \to (g, t + 1)$ (projecting to the empty word in $R$), and vertical edges $(g, 0) \xrightarrow{X} (g X, 0)$ and $(g, h) \xrightarrow{Y} (g Y, h)$. Because $\pi_{\mathcal{C}}(X) \in C_0 = \Stab_A(\tilde{v}_0)$ and $\pi_{\mathcal{C}}(Y) \in C_h = \Stab_A(\tilde{v}_h)$, we have $\pi_{\mathcal{C}}(g X) \cdot \tilde{v}_0 = \pi_{\mathcal{C}}(g) \cdot \tilde{v}_0$ and $\pi_{\mathcal{C}}(g Y) \cdot \tilde{v}_h = \pi_{\mathcal{C}}(g) \cdot \tilde{v}_h$, so
\[
\widetilde{\Phi} \colon \widetilde{R}_h \longrightarrow T_A, \qquad \widetilde{\Phi}(g, t) = \pi_{\mathcal{C}}(g) \cdot \tilde{v}_t,
\]
defines an $F(X, Y)$-equivariant map of trees that maps each horizontal edge $(g, t) \to (g, t+1)$ to $\pi_{\mathcal{C}}(g) \cdot \tilde{e}_t$ and collapses every vertical $X$-edge and $Y$-edge to a vertex. Quotienting the domain by $\ker(\chi)$ and the codomain by $K = \pi_{\mathcal{C}}(\ker(\chi))$ yields $\widehat{\Phi} \colon \widehat{R}_h \to \Delta$, sending $(q, t) \mapsto (t, q \bmod H_t)$ and collapsing all vertical edges (indeed $H_0 \mid a$ and $H_h \mid b$). For $L\ge a+b$, restricting $\widehat{R}_h$ to $0 \le q < L$ gives a finite connected graph $I_{L, h}$ whose horizontal contraction is $I_L$, and in which the vertical edges $(q, 0) \xrightarrow{X} (q + a, 0)$ ($0 \le q < L - a$) and $(q, h) \xrightarrow{Y} (q + b, h)$ ($0 \le q < L - b$) form $a + b$ disjoint linear paths---a forest $F_{\mathrm{vert}} \subset I_{L, h}$. Contracting $F_{\mathrm{vert}}$ produces the graph $\Lambda_L$ constructed from $L$ horizontal segments of length $h$ indexed by $0 \le q < L$ by identifying left endpoints $(q, 0)$ of equal residue modulo $a$ and right endpoints $(q, h)$ of equal residue modulo $b$, with interiors disjoint, together with the quotient graph morphism $\Phi_L \colon \Lambda_L \to \Delta$ defined by
\[
\Phi_L(q, t) = (t, q \bmod H_t), \qquad \Phi_L\bigl((q, t) \to (q, t+1)\bigr) = (t, q \bmod E_t).
\]
Because both horizontal contraction $I_{L, h} \xrightarrow{\sim} I_L$ and vertical-forest contraction $I_{L, h} \xrightarrow{\sim} \Lambda_L$ are homotopy equivalences, and both $\widetilde{R}_h$ and $T_A$ are trees, under $\pi_1(I_L, 0) \le \pi_1(\widehat{R}, 0) \cong \ker(\chi)$ and $\pi_1(\Delta, (0, 0)) \cong K$ the induced homomorphism $(\Phi_L)_* \colon \pi_1(\Lambda_L, [0, 0]) \to \pi_1(\Delta, (0, 0))$ agrees canonically with the restriction $\pi_{\mathcal{C}}|_{\pi_1(I_L, 0)} \colon \pi_1(I_L, 0) \to K$.

\begin{lemma}[Interval connectivity and consecutive basis loops]\label{lem:consecutive-basis}
Let $a, b \in \Z_{>0}$ with $\gcd(a, b) = 1$.
\begin{enumerate}
\item The subgraph $I_{a+b}$ on $\{0, \dots, a + b - 1\}$ is a single simple cycle of length $a + b$ (consisting of $b$ edges of label $X$ from $q$ to $q + a$ for $0 \le q < b$ and $a$ reversed edges of label $Y^{-1}$ from $q$ to $q - b$ for $b \le q < a + b$), and $I_{a+b-1}$ on $\{0, \dots, a + b - 2\}$ is a simple path (tree). For every $L \ge a + b$, $I_L$ is connected and $\pi_1(I_L, 0)$ is free of rank $L - a - b + 1$.
\item There exists an explicit Euclidean free basis $(z, t)$ of $F(X, Y)$ with $\chi(z) = 0$ and $\chi(t) = 1$ whose walks in $\widehat{R}$ starting at $0$ visit only vertices in $\{0, \dots, a + b - 1\}$. For this basis, $\pi_1(I_{a+b}, 0) = \gen{z_0}$, and for every $f \ge 1$ and $D = a + b + f - 1$, one has $\pi_1(I_D, 0) = \gen{z_0, z_1, \dots, z_{f-1}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) In $I_{a+b}$, the $X$-edges connect $q \to q + a$ for $0 \le q < b$ and the $Y$-edges connect $q' \to q' + b$ for $0 \le q' < a$ (equivalently $q \to q - b$ along $Y^{-1}$ for $b \le q < a + b$). Thus the map $q \mapsto q + a$ ($0 \le q < b$), $q \mapsto q - b$ ($b \le q < a + b$) equals $q \mapsto (q + a) \bmod (a + b)$, which has a single orbit of size $a + b$ because $\gcd(a, a + b) = \gcd(a, b) = 1$, and uses all $b + a$ edges of $I_{a+b}$. Hence $I_{a+b}$ is a single simple cycle, and deleting the top vertex $a + b - 1$ (along with its two incident cycle edges) leaves a simple path $I_{a+b-1}$ on $\{0, \dots, a + b - 2\}$. For $L \ge a + b$, each vertex $q \in \{a + b, \dots, L - 1\}$ connects via $e_{X, q - a}$ to $q-a\in \{0,\ldots,q-1\}$, so $I_L$ is connected of Euler rank $1 + (L - a) + (L - b) - L = L - a - b + 1$.

(2) Construct words $z(X, Y)$ and $t(X, Y)$ over $\{X^{\pm 1}, Y^{\pm 1}\}$ by recursion on $a + b$:
\begin{itemize}
\item if $(a, b) = (1, 1)$, set $z = X Y^{-1}$ and $t = X$, whose walks from $0$ visit $\{0, 1\}$;
\item if $a > b$, construct $(z'(U, V), t'(U, V))$ for weights $(a - b, b)$ (whose walks from $0$ stay in $[0, (a - b) + b - 1] = [0, a - 1]$) and substitute $U \mapsto X Y^{-1}$, $U^{-1} \mapsto Y X^{-1}$, $V \mapsto Y$, $V^{-1} \mapsto Y^{-1}$;
\item if $b > a$, construct $(z'(U, V), t'(U, V))$ for weights $(a, b - a)$ (staying in $[0, b - 1]$) and substitute $U \mapsto X$, $V \mapsto Y X^{-1}$, $V^{-1} \mapsto X Y^{-1}$.
\end{itemize}
In the case $a > b$, expanding a step $+U$ from $h_{\mathrm{old}}$ to $h'_{\mathrm{old}} = h_{\mathrm{old}} + a - b \in [0, a - 1]$ visits intermediate height $h_{\mathrm{old}} + a = h'_{\mathrm{old}} + b \in [a, a + b - 1]$, and expanding $-U = Y X^{-1}$ from $h_{\mathrm{old}} \in [0, a - 1]$ to $h_{\mathrm{old}} - (a - b) \in [0, a - 1]$ visits intermediate height $h_{\mathrm{old}} + b \in [b, a + b - 1]$; $V^{\pm 1}$ steps stay in $[0, a - 1]$. The case $b > a$ is symmetric. Thus $(z, t)$ is a free basis of $F(X, Y)$ (built by elementary Nielsen transformations) whose walks from $0$ stay in $[0, a + b - 1]$, and shifting by $s \ge 0$ places walks from height $s$ inside $[s, s + a + b - 1]$.

For $D = a + b + f - 1$ ($f \ge 1$) and $0 \le j \le f - 1$, the walk of $z_j = t^j z t^{-j}$ from $0$ traverses $t$ from heights $0, \dots, j - 1$, traverses $z$ from height $j$ (staying in $[j, j + a + b - 1] \subseteq [0, a + b + f - 2] = [0, D - 1]$), and returns along $t^{-j}$, so $z_0, \dots, z_{f-1} \in \pi_1(I_D, 0)$. The coordinate retraction $\ker(\chi) \twoheadrightarrow H := \gen{z_0, \dots, z_{f-1}}$ killing $z_i$ for $i \notin \{0, \dots, f - 1\}$ restricts on $\pi_1(I_D, 0) \supseteq H$ to a surjection from the rank-$f$ free group $\pi_1(I_D, 0)$ onto the rank-$f$ free group $H$. By the Hopfian property of finitely generated free groups (or Kurosh's theorem), that restriction is an isomorphism and $\pi_1(I_D, 0) = H$. At $f = 1$, $D = a + b$ gives $\pi_1(I_{a+b}, 0) = \gen{z_0}$.
\end{proof}

Recall Stallings folding~\cite[3.2--3.3, 4.4 and 5.1]{Stallings1983} for a graph morphism $\psi \colon \Gamma \to \Delta$: whenever two distinct edges $e_1, e_2$ of $\Gamma$ share an endpoint with the same orientation and satisfy $\psi(e_1) = \psi(e_2)$ in $\Delta$ (note that $\Delta$ is bipartite across levels $0, \dots, h$ and hence has no self-loops, so $\Gamma$ also has no self-loops), identify $e_1$ with $e_2$ and identify their other endpoints. We say that folding $\Phi_D \colon \Lambda_D \to \Delta$ ($D = a + b + f - 1$) \emph{accepts} $\mathcal{C}$ if repeated Stallings folds terminate in a graph isomorphism onto $\Delta$ (and we also declare the single-vertex chain $h = 0$ accepted).

\begin{proposition}[Finite-interval fold acceptance and relator extraction]\label{prop:interval-fold}
Let $\mathcal{C}$ be a strict divisor chain of length $h > 0$ for $(m, n)$ satisfying~\eqref{eq:edge-indices}, with height-kernel graph $\Delta$, rank $f \ge 1$ as in~\eqref{eq:kernel-rank}, and $D = a + b + f - 1$.
\begin{enumerate}
\item Stallings folding of $\Phi_D \colon \Lambda_D \to \Delta$ accepts $\mathcal{C}$ if and only if $\ker(\pi_{\mathcal{C}} \colon F(X, Y) \to A(\mathcal{C}))$ is normally generated in $F(X, Y)$ by a single element.
\item When $\mathcal{C}$ is accepted, Stallings folding of $\Phi_{D+1} \colon \Lambda_{D+1} \to \Delta$ also terminates in an isomorphism onto $\Delta$ and performs \emph{exactly one} fold of two edges whose far endpoints are already identified; lifting the two-edge cycle killed by that unique rank-decreasing fold back to $I_{D+1}$ yields an element $r_* \in \pi_1(I_{D+1}, 0) \le F(X, Y)$ satisfying $\Ncl{r_*}_{F(X, Y)} = \ker(\pi_{\mathcal{C}})$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Choose the Euclidean basis $(z, t)$ of Lemma~\ref{lem:consecutive-basis}(2), so $\pi_1(I_D, 0) = \gen{z_0, \dots, z_{f-1}}$ and $(\Phi_D)_* \colon \pi_1(\Lambda_D, [0, 0]) \to \pi_1(\Delta, (0, 0))$ identifies with $\pi_{\mathcal{C}}|_{\pi_1(I_D, 0)} \colon \gen{z_0, \dots, z_{f-1}} \to K$.

Suppose first that $\ker(\pi_{\mathcal{C}}) = \Ncl{r}_{F(X, Y)}$ for some $r \in F(X, Y)$. Since $X^m Y^{-n} \in \ker(\pi_{\mathcal{C}})$, $r$ is a normal root of $X^m Y^{-n}$ with $Q = A(\mathcal{C})$ and $\rk(K) = f \ge 1$. Lemma~\ref{lem:height-kernel-free}(2) forces $w = \rk(K) = f$ and shows that $K$ is generated by $\pi_{\mathcal{C}}(z_0), \dots, \pi_{\mathcal{C}}(z_{f-1})$, so $(\Phi_D)_*$ is surjective. Stallings folds preserve connectivity and the fundamental-group image in $\pi_1(\Delta)$ while decreasing edge count, terminating in a finite connected immersion $\psi_{\mathrm{fin}} \colon \Gamma_{\mathrm{fin}} \to \Delta$ that is still $\pi_1$-surjective. We verify that any $\pi_1$-surjective immersion $\psi_{\mathrm{fin}} \colon \Gamma_{\mathrm{fin}} \to \Delta$ into a finite connected graph $\Delta$ of minimum valency at least $2$ is a graph isomorphism:
\begin{itemize}
\item \emph{Vertex and edge injectivity:} If $u_1 \neq u_2$ in $\Gamma_{\mathrm{fin}}$ satisfied $\psi_{\mathrm{fin}}(u_1) = \psi_{\mathrm{fin}}(u_2) = v$, a reduced path $\alpha$ from $u_1$ to $u_2$ in $\Gamma_{\mathrm{fin}}$ would project to a nonempty reduced loop $\beta$ at $v$ in $\Delta$. By $\pi_1$-surjectivity (conjugating to the basepoint and reducing), $\beta$ would also lift to a reduced \emph{closed} loop at $u_1$ in $\Gamma_{\mathrm{fin}}$, contradicting unique path lifting for the immersion $\psi_{\mathrm{fin}}$ and forcing $u_1 = u_2$. Local injectivity then gives edge injectivity.
\item \emph{Edge and vertex surjectivity.} The image is now a connected subgraph of $\Delta$ with the same fundamental group. Extend a spanning tree of the image to a spanning tree of $\Delta$. Each new edge outside that tree would contribute an independent generator to $\pi_1(\Delta)$, contrary to surjectivity. Any remaining addition would be a finite tree attached at a single vertex, giving a vertex of valency one. Thus the image is all of $\Delta$.
\end{itemize}
Hence folding $\Phi_D$ terminates in an isomorphism onto $\Delta$, i.e.\ accepts $\mathcal{C}$.

Conversely, suppose folding $\Phi_D \colon \Lambda_D \to \Delta$ terminates in an isomorphism onto $\Delta$. Because $\rk(\pi_1(\Lambda_D)) = \rk(\pi_1(I_D)) = f = \rk(\pi_1(\Delta))$ and a fold with distinct far endpoints is a homotopy equivalence whereas a fold with equal far endpoints strictly lowers $\rk(\pi_1)$ by $1$, every fold executed on $\Lambda_D$ must have distinct far endpoints. Thus $(\Phi_D)_*$---and hence $\pi_{\mathcal{C}}|_{\pi_1(I_D, 0)} \colon \pi_1(I_D, 0) \xrightarrow{\sim} K$---is an isomorphism.

(2) Assume now that $\mathcal{C}$ is accepted, so $\pi_{\mathcal{C}}|_{\pi_1(I_D, 0)} \colon \pi_1(I_D, 0) \xrightarrow{\sim} K$ is an isomorphism. In $I_{D+1}$ (vertices $\{0, \dots, D\}$), we have $\rk(\pi_1(I_{D+1}, 0)) = f + 1$, and $I_D \subset I_{D+1}$ ensures that $(\Phi_{D+1})_* \colon \pi_1(\Lambda_{D+1}) \to \pi_1(\Delta)$ is also surjective. By the immersion argument of~(1), folding $\Phi_{D+1} \colon \Lambda_{D+1} \to \Delta$ must terminate in an isomorphism onto $\Delta$ (rank $f$). Because initial rank is $f + 1$ and final rank is $f$, \emph{exactly one} fold in the sequence merges two parallel edges $e_1, e_2$ whose far endpoints are already identified (killing the normal closure of the loop $e_1 e_2^{-1}$ and lowering rank from $f + 1$ to $f$), while all other folds are homotopy equivalences. Lifting $e_1 e_2^{-1}$ back through the preceding homotopy-equivalent folds and the forest contraction $I_{D+1, h} \xrightarrow{\sim} \Lambda_{D+1}$ yields an element $r_* \in \pi_1(I_{D+1}, 0) \le \ker(\chi)$ such that
\[
\ker\bigl(\pi_{\mathcal{C}}|_{\pi_1(I_{D+1}, 0)} \colon \pi_1(I_{D+1}, 0) \to K\bigr) = \Ncl{r_*}_{\pi_1(I_{D+1}, 0)}
\]
and $\pi_{\mathcal{C}}$ induces an isomorphism $\pi_1(I_{D+1}, 0) / \Ncl{r_*}_{\pi_1(I_{D+1}, 0)} \xrightarrow{\sim} K$.

Consider the two $D$-vertex subgraphs $I_D^- = I_D$ (on $\{0, \dots, D - 1\}$) and $I_D^+ = t \cdot I_D$ (on $\{1, \dots, D\}$) inside $I_{D+1}$. Because $f \ge 1$ and $a, b \ge 1$, we have $D = a + b + f - 1 \ge a + b > \max(a, b)$, so no edge of step $+a$ or $+b$ can join $0$ directly to $D$. Hence $I_{D+1} = I_D^- \cup I_D^+$, and their intersection $I_D^- \cap I_D^+$ is the induced subgraph on $\{1, \dots, D - 1\} \neq \varnothing$ ($D - 1 \ge 1 + 1 + 1 - 2 = 1$), which is isomorphic to $I_{D-1}$. Since $D - 1 \ge a + b - 1$, Lemma~\ref{lem:consecutive-basis}(1) guarantees that $I_D^- \cap I_D^+$ is connected and contains vertex $1$. Basing fundamental groups at $1$, both composites
\[
\pi_1(I_D^\pm, 1) \longrightarrow \pi_1(I_{D+1}, 1) / \Ncl{r_*} \xrightarrow{\;\sim\;} K
\]
are isomorphisms (for $I_D^+$ by height-shift equivariance $\pi_{\mathcal{C}}(t w t^{-1}) = \pi_{\mathcal{C}}(t) \pi_{\mathcal{C}}(w) \pi_{\mathcal{C}}(t)^{-1}$, conjugation being an automorphism of $K \trianglelefteq A$). Therefore both inclusion maps $\pi_1(I_D^-, 1) \to \pi_1(I_{D+1}, 1)/\Ncl{r_*}$ and $\pi_1(I_D^+, 1) \to \pi_1(I_{D+1}, 1)/\Ncl{r_*}$ are isomorphisms.

In the full height cover $\widehat{R} = \bigcup_{k \in \Z} t^k I_{D+1}$, adjacent translates $t^k I_{D+1}$ and $t^{k+1} I_{D+1}$ intersect along the connected subgraph $t^k I_D^+ = t^{k+1} I_D^-$. Applying Seifert--van Kampen (attaching a $2$-cell along the translated loop based at $k$ in each $t^k I_{D+1}$, which represents $t^k r_*t^{-k}$ after using the path $t^k$ from $0$ to $k$ in the full cover) across every finite union $\bigcup_{k=p}^q t^k I_{D+1}$ glues successive vertex groups $G_k \cong K$ along isomorphisms $\pi_1(t^k I_D^+) \xrightarrow{\sim} G_k$ and $\pi_1(t^{k+1} I_D^-) \xrightarrow{\sim} G_{k+1}$, and passing to the direct limit over $p \le 0 \le q$ proves that
\[
\ker(\chi) / \Ncl{\{t^k r_* t^{-k} : k \in \Z\}}_{\ker(\chi)} \xrightarrow{\;\sim\;} K
\]
is an isomorphism. Finally, since $F(X, Y) = \ker(\chi) \rtimes \gen{t}$, every $F(X, Y)$-conjugate $(h t^k) r_* (h t^k)^{-1} = h(t^k r_* t^{-k})h^{-1}$ ($h \in \ker(\chi), k \in \Z$) lies in $\Ncl{\{t^k r_* t^{-k} : k \in \Z\}}_{\ker(\chi)}$, so $N := \Ncl{r_*}_{F(X, Y)} = \Ncl{\{t^k r_* t^{-k} : k \in \Z\}}_{\ker(\chi)} \subseteq \ker(\chi)$. Comparing the short exact sequences $1 \to \ker(\chi)/N \to F(X, Y)/N \to \Z \to 1$ and $1 \to K \to A(\mathcal{C}) \to \Z \to 1$ via the short five lemma shows that $F(X, Y)/N \xrightarrow{\sim} A(\mathcal{C})$ is an isomorphism, i.e.\ $\ker(\pi_{\mathcal{C}}) = \Ncl{r_*}_{F(X, Y)}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:independent}]
By replacing $X$ with $X^{\sgn(m)}$ and $Y$ with $Y^{\sgn(n)}$ if needed, assume first $m, n > 0$, and retain $a = n/\gcd(m, n)$, $b = m/\gcd(m, n)$.

(1) For $h = 0$, the accepted chain $\bigl((1, 1)\bigr)$ has $\ker(\pi_{\mathcal{C}}) = \ker(\chi) = \Ncl{z_0}_{F(X, Y)}$; by Lemma~\ref{lem:consecutive-basis}(1)--(2), one explicit representative is the length-$(a + b)$ simple cycle word read around $I_{a+b}$ (traversing $X$ from $q$ when $0 \le q < b$ and $Y^{-1}$ when $b \le q < a + b$). Combining Lemma~\ref{lem:segment}, Proposition~\ref{prop:interval-fold}, and Magnus's equal-normal-closure theorem~\cite[\S 6]{Magnus1930} establishes the bijection between accepted strict divisor chains for $(m, n)$ and unoriented normal-root classes of $X^m Y^{-n}$ in $F(X, Y)$.

To prove~\eqref{eq:chain-bound}, note that a strict divisor chain $\bigl((i_0, j_0), \dots, (i_h, j_h)\bigr)$ of length $h \ge 0$ independently specifies a strict chain $1 = i_0 \mid i_1 \mid \cdots \mid i_h \mid m$ ($c_h(m)$ choices) and, read in reverse, a strict chain $1 = j_h \mid j_{h-1} \mid \cdots \mid j_0 \mid n$ ($c_h(n)$ choices), giving $N(m, n) \le \sum_{h \ge 0} c_h(m) c_h(n)$. For any positive integer $r \ge 1$, let $F(r)$ count ordered factorizations of $r$ into factors $\ge 2$ (with $F(1) = 1$ for the empty factorization). Since $\sum_{d=2}^\infty d^{-2} < \sum_{d=2}^\infty \frac{1}{d(d-1)} = 1$, strong induction gives $F(1) = 1 \le 1^2$ and, for $r \ge 2$,
\[
F(r) = \sum_{\substack{d \mid r \\ d \ge 2}} F(r/d) \le r^2 \sum_{d=2}^\infty \frac{1}{d^2} < r^2.
\]
Writing $i_h = m/k$ as $k$ runs over positive divisors of $m$, we have $\sum_{h \ge 0} c_h(m) = \sum_{k \mid m} F(m/k)$. For $m = 1$ this sum is $1 < 2 = 2 m^2$; for $m \ge 2$ the $k = 1$ term satisfies $F(m) < m^2$ strictly, so
\[
\sum_{h \ge 0} c_h(m) = \sum_{k \mid m} F(m/k) < m^2 \sum_{k=1}^\infty \frac{1}{k^2} < m^2 \biggl(1 + \sum_{k=2}^\infty \frac{1}{k(k-1)}\biggr) = 2 m^2.
\]
Hence $\sum_{h \ge 0} c_h(m) c_h(n) \le \bigl(\sum_{h \ge 0} c_h(m)\bigr)\bigl(\sum_{h \ge 0} c_h(n)\bigr) < (2 m^2)(2 n^2) = 4(mn)^2$.

(2) Enumerating divisors of $m$ and $n$ by trial division, generating the $< 2 m^2$ and $< 2 n^2$ strict chains of each length $h \le \lfloor \log_2 \min(m, n)\rfloor$, and testing~\eqref{eq:edge-indices} take deterministic time polynomial in $m + n$. For each chain of length $h > 0$ passing~\eqref{eq:edge-indices}, each edge has $H_t,H_{t+1}\le E_t\le \lcm(m,n)\le mn$, so $f \le 1 + h m n$, $D = a + b + f - 1 \le m + n + h m n$, and $I_{D+1, h}$ has $|V| = (D + 1)(h + 1) = O(mn (\log(mn + 2))^2)$ vertices and $|E_{\mathrm{horiz}}| = (D + 1)h = O(mn (\log(mn + 2))^2)$ horizontal edges. A fold deletes one edge. Even comparing all pairs of oriented incidences anew after each fold gives deterministic polynomial time for testing acceptance.

To construct a polynomial-size signed straight-line program $\mathcal{P}$ over $(X, Y)$ for $r_*$ on $\Lambda_{D+1}$ when $h > 0$ is accepted, maintain a disjoint-set (union--find) forest without path compression on the vertex set $\{0, \dots, D\} \times \{0, \dots, h\}$ of $I_{D+1, h}$, where each non-root vertex $u$ stores a parent $\mathrm{par}(u)$ and a signed straight-line program slot $\mathrm{wt}(u)$ representing a lifted path word in $F(X, Y)$ from $u$ to $\mathrm{par}(u)$:
\begin{itemize}
\item Querying $\mathrm{root}(v)$ walks up at most $|V|$ parent pointers and appends at most $|V|$ binary concatenation steps to $\mathcal{P}$, returning the representative $r_v$ and a slot $p_v$ for the path $v \to r_v$.
\item Initially each vertex represents itself. Process the vertical edges in increasing order of $q$, joining $(q,0)$ to $(q+a,0)$ with weight $X$ and $(q,h)$ to $(q+b,h)$ with weight $Y$ whenever the two endpoints lie in the interval. These are disjoint paths oriented toward increasing height, so both endpoints are current roots at the time of each join. This contracts $F_{\mathrm{vert}}$ to form $\Lambda_{D+1}$.
\item In each pass query both endpoints of every active horizontal edge. Scan \emph{both orientations} of the edges $((q, t), (q, t + 1))$ (each carrying the trivial word $1 \in F(X, Y)$ and target label $(t,q\bmod E_t,\pm)$ with the direction sign). Group incidences by their initial root and target label, including the sign. Stop if all groups are singletons. Otherwise choose one pair of active edges $(x \to y)$ and $(x' \to y')$ from the same group. Thus $\mathrm{root}(x) = (u, p_x)$ and $\mathrm{root}(x') = (u, p_{x'})$. Form the bridge word slot $w_{\mathrm{br}} = p_x p_{x'}^{-1}$ (lifted path $y \xrightarrow{1} x \xrightarrow{p_x} u \xrightarrow{p_{x'}^{-1}} x' \xrightarrow{1} y'$), discard $(x' \to y')$, and query $(r_y, p_y) = \mathrm{root}(y)$, $(r_{y'}, p_{y'}) = \mathrm{root}(y')$. If $r_y \neq r_{y'}$ (rank-preserving fold), set $\mathrm{par}(r_y) = r_{y'}$ with weight $p_y^{-1} w_{\mathrm{br}} p_{y'}$; if $r_y = r_{y'}$ (the unique rank-decreasing fold of Proposition~\ref{prop:interval-fold}(2)), record the closed-loop slot $o := w_{\mathrm{br}} p_{y'} p_y^{-1}$ (conjugate in $F(X,Y)$ to $r_*$ up to inversion).
\end{itemize}
For correctness, every stored parent path becomes null relative to its identified endpoints in the graph obtained so far. This holds at the vertical contraction. In each subsequent identification the two horizontal edges of the bridge become the same edge, traversed in opposite directions, and the older connecting paths are already null. At the rank loss the recorded path therefore represents the two-edge cycle in the graph just before that fold, up to change of basepoint. The previous folds are homotopy equivalences, so this gives exactly the lift needed in Proposition~\ref{prop:interval-fold}. These path arguments use the graph before horizontal contraction. The instruction slots record only the words left after horizontal contraction.

There are at most $|E_{\mathrm{horiz}}|+1$ passes with $O(|E_{\mathrm{horiz}}|^2)$ total root queries. Deterministic sorting of incidence keys in each pass costs polynomial time. The total number of signed concatenation steps is $O(|E_{\mathrm{horiz}}|^2 |V|)$, a fixed polynomial in $m+n$. Basis inversions for the original signs are implemented by signed terminal references.

(3) Suppose $m = p^\alpha$ and $n = p^\beta$ for a prime $p$, and by symmetry assume $\alpha \ge \beta \ge 0$, so $g_0 = p^\beta$, $a = 1$, and $b = p^{\alpha - \beta}$. The zero-edge chain $\bigl((1, 1)\bigr)$ is always accepted and represented by the $I_{1+b}$ cycle $X^b Y^{-1} = X^{p^{\alpha-\beta}} Y^{-1}$ ($\ell = 0$). If $\beta = 0$, $j_0 \mid 1$ prevents $h \ge 1$, giving $N(p^\alpha, 1) = 1 = 1 + \min(\alpha, 0)$. Assume $\beta \ge 1$ and let $\mathcal{C}$ be a strict chain of length $h \ge 1$ passing~\eqref{eq:edge-indices}. Since $a = 1$ and $i_0 = 1$, we have $H_0 = \gcd(1, b j_0) = 1$, so~\eqref{eq:edge-indices} gives $E_0 = i_1 H_0 = i_1$. Moreover $E_0 / H_1 = j_0 / j_1 > 1$ gives $H_1 < i_1$; because $i_1$ and $b j_1$ are both powers of $p$, $H_1 = \gcd(i_1, b j_1) = \min(i_1, b j_1) < i_1$ forces $H_1 = b j_1$. Substituting $E_0 = i_1$ and $H_1 = b j_1$ into $E_0 / H_1 = j_0 / j_1$ yields $i_1 = b j_0$. A second edge ($h \ge 2$) is impossible because $E_1 = \gcd(i_2, b j_1) \le b j_1 = H_1$ would contradict $E_1 / H_1 = i_2 / i_1 > 1$. Thus $h = 1$, $j_1 = 1$, $j_0 = p^\ell$ for some $1 \le \ell \le \beta$, and $i_1 = b p^\ell = p^{\alpha - \beta + \ell} \mid p^\alpha$. Conversely, for each $1 \le \ell \le \beta$, the one-edge chain $\bigl((1, p^\ell), (p^{\alpha-\beta+\ell}, 1)\bigr)$ has $H_0 = 1 = a$, $H_1 = p^{\alpha-\beta} = b$, and $E_0 = p^{\alpha-\beta+\ell}$, passing~\eqref{eq:edge-indices}; because $\bar{X}$ (height $a = H_0$) generates $C_0$ and $\bar{Y}$ (height $b = H_1$) generates $C_1$, the marked amalgam $C_0 *_{D_0} C_1$ has the exact one-relator presentation $\gen{X, Y \mid X^{p^{\alpha-\beta+\ell}} = Y^{p^\ell}}$ and is accepted with representative $X^{p^{\alpha-\beta+\ell}} Y^{-p^\ell}$. Including $\ell = 0$ gives $1 + \beta = 1 + \min(\alpha, \beta)$ classes.
\end{proof}

\section{Window intersections and endpoint reduction for separated words}\label{sec:windows}

We now turn to Theorem~\ref{thm:separated}. Let $G$ be a free group, $F = G * \gen{T}$, and $u = U_d V_0^{-1} = x_d^k y_0^{-\ell}$ with $d > 0$, $U, V \in G \setminus \{1\}$, $[U] \neq [V]$ in $G\ab$, and indivisible $x, y \in G$ chosen with $y = x$ whenever $\gen{x} = \gen{y}$.

First, we reduce the structural classification to finite base rank. Let $\mathcal{A}$ be a free basis of $G$ and let $\mathcal{A}_0 \subseteq \mathcal{A}$ be the finite nonempty set of basis letters appearing in the reduced spellings of $U$ and $V$ (so $x, y \in G_{\rm fin}:= F(\mathcal{A}_0)$ and $u \in F_0 := G_{\rm fin} * \gen{T}$). If $r \in F$ satisfies $u \in \Ncl{r}_F$, replace $r$ by a cyclically reduced conjugate $r'$ in the free basis $\mathcal{A} \sqcup \{T\}$. By Magnus's Freiheitssatz~\cite[\S 1]{Magnus1930}, no letter $c \in \mathcal{A} \setminus \mathcal{A}_0$ can appear in $r'$, for otherwise $F_0$ would embed injectively into $F / \Ncl{r'}_F$, contradicting $1 \neq u \in \Ncl{r'}_F$. Retracting $F \twoheadrightarrow F_0$ by killing $\mathcal{A} \setminus \mathcal{A}_0$ shows that $u \in \Ncl{r'}_{F_0}$, that unoriented conjugacy in $F_0$ agrees with unoriented conjugacy in $F$ on elements of $F_0$, and that an unoriented class in $F_0$ meets $G$ if and only if it meets $G_{\rm fin}$. We may therefore assume throughout Sections~\ref{sec:windows} and~\ref{sec:transport} that $G$ has finite rank $m_0 = |\mathcal{A}_0| \ge 1$.

Let $\chi_T \colon F \to \Z$ be the $T$-height homomorphism killing $G$ and sending $T \mapsto 1$, with kernel $\ker(\chi_T) = *_{i \in \Z} G_i$ ($G_i = T^i G T^{-i}$). Since $[u] = ([U] - [V], 0) \neq (0, 0)$ in $F\ab = G\ab \oplus \Z$, Lemma~\ref{lem:orientation} gives $b \, \chi_T(r) = \chi_T(u) = 0$ with $b \neq 0$, so $\chi_T(r) = 0$ and $r \in *_{i \in \Z} G_i$. Cyclically reduce $r$ in the free product $*_{i \in \Z} G_i$ and conjugate by a power of $T$ so that the minimum factor index $i$ occurring in the shifted element $r_0$ is $0$, and let $e \ge 0$ be the maximum factor index occurring in $r_0$.

If $e = 0$, then $r_0 \in G_0 = G$. Because $F / \Ncl{r_0}_F \cong (G / \Ncl{r_0}_G) * \gen{T}$ and $d > 0$, free-product normal form implies that $T^d U T^{-d} V^{-1} = 1$ in $(G / \Ncl{r_0}_G) * \gen{T}$ if and only if $U = 1$ and $V = 1$ in $G / \Ncl{r_0}_G$, i.e.\ $r_0$ is a common normal root of $U$ and $V$ in $G$. Conversely, any $F$-conjugate $(h T^q) s^{\pm 1} (h T^q)^{-1} = h s_q^{\pm 1} h^{-1}$ ($h \in *_{i \in \Z} G_i$, $s \in G \setminus \{1\}$) has cyclically reduced free-product length $1$ in $G_q$ and hence width $e = 0$, while retracting $F \twoheadrightarrow G$ ($T \mapsto 1$) shows that two elements of $G$ are unorientedly conjugate in $F$ if and only if they are unorientedly conjugate in $G$. This proves Theorem~\ref{thm:separated}(3): in particular, $\Z$-linear independence of $[U], [V]$ in $G\ab$ rules out $[U] = b_1[r_0], [V] = b_2[r_0]$, whereas for $G = \gen{x} \cong \Z$ the common normal roots of $x^k$ and $x^\ell$ up to sign are precisely $\{x^a : a > 0,\, a \mid \gcd(|k|, |\ell|)\}$.

Assume henceforth $e > 0$. Writing each $G_p$-syllable of $r_0$ as a freely reduced word in $\mathcal{A}_p = T^p \mathcal{A}_0 T^{-p}$, the alternating free-product normal form of $r_0$ (of syllable length at least $2$, with distinct initial and final factors) ensures that $r_0$ is cyclically reduced in the combined free basis $\bigsqcup_{p=0}^e \mathcal{A}_p$ and involves at least one letter from $\mathcal{A}_0$ and at least one letter from $\mathcal{A}_e$. Setting $r_i = T^i r_0 T^{-i}$, the height-zero quotient $K_T := (*_{p \in \Z} G_p) / \Ncl{\{r_i : i \in \Z\}}$ is the iterated amalgamated line of one-relator window groups
\[
B_i = \bigl(*_{p=i}^{i+e} G_p\bigr) / \Ncl{r_i}, \qquad L_i = *_{p=i}^{i+e-1} G_p,
\]
with $L_i$ amalgamated between $B_{i-1}$ and $B_i$, where each $L_i$ and $L_{i+1}$ embeds injectively into $B_i$ by Magnus's Freiheitssatz. In particular, every $B_i$ and $L_i$ embeds into $K_T$, and for $q_1 \le q_2$, cutting the amalgamated line at $L_q$ shows that $L_{q_1} \cap L_{q_2} \subseteq L_q$ for every $q_1 \le q \le q_2$.

\begin{lemma}[Adjacent window intersections and iterated overlaps]\label{lem:adjacent-windows}
Let $e > 0$ be as above, and write $\sigma$ for conjugation by $T$ on $K_T$.
\begin{enumerate}
\item One has $1 \le e \le d$, and for every $p \in \Z$ the element $x_p^k = y_{p-d}^\ell \in K_T$ belongs to $L_i$ for all $p - d - e + 1 \le i \le p$.
\item There exist positive divisors $c_L \mid |\ell|$ and $c_R \mid |k|$ such that for every $i \in \Z$, inside $B_i \le K_T$ one has
\[
L_i \cap L_{i+1} = \gen{y_i^{c_L}} * G_{i+1} * \cdots * G_{i+e-1} = G_{i+1} * \cdots * G_{i+e-1} * \gen{x_{i+e}^{c_R}}.
\]
\item Set $J_j := \bigcap_{i=0}^j L_i$ for $j \ge 0$. For $0 \le j \le e$, $J_j$ decomposes inside $L_j$ as $G_j * \cdots * G_{e-1}$ freely joined to one nontrivial cyclic subgroup of $\gen{x_p}$ for each $e \le p < e + j$, and $J_e$ decomposes inside $L_0$ as a free product of $e$ nontrivial cyclic subgroups of $\gen{y_0}, \dots, \gen{y_{e-1}}$.
\item If $x \neq y$, then $e = d$. If $x = y$, then for every $j \ge e$ the intersection $J_j$ has free rank $e$ and decomposes both inside $L_0$ as $*_{q=0}^{e-1} \gen{x_q^{a_{j, q}}}$ and inside $L_j$ as $*_{p=j}^{j+e-1} \gen{x_p^{b_{j, p}}}$ for positive integers $a_{j, q}, b_{j, p}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $e > d$, then $0 < d \le e - 1$, so $y_0^\ell \in G_0 \setminus \{1\}$ and $x_d^k \in G_d \setminus \{1\}$ would lie in distinct free factors of the single free-product overlap $L_0 \hookrightarrow K_T$, contradicting $x_d^k = y_0^\ell$ in $K_T$. Thus $e \le d$. For any $p \in \Z$, $y_{p-d}^\ell \in G_{p-d} \subseteq L_{p-d-e+1}$ and $x_p^k \in G_p \subseteq L_p$, with $p - d - e + 1 \le p$, so cutting the line places $x_p^k = y_{p-d}^\ell$ in $L_i$ for all $p - d - e + 1 \le i \le p$.

(2) In the one-relator group $B_i = F\bigl(\bigsqcup_{p=i}^{i+e} \mathcal{A}_p\bigr) / \Ncl{r_i}$, the subsets $\mathcal{S}_1 = \bigsqcup_{p=i}^{i+e-1} \mathcal{A}_p$ and $\mathcal{S}_2 = \bigsqcup_{p=i+1}^{i+e} \mathcal{A}_p$ generate the Magnus subgroups $L_i$ and $L_{i+1}$, with $|\mathcal{S}_1 \cap \mathcal{S}_2| = (e - 1) m_0$. By Collins's theorem on intersections of Magnus subgroups~\cite{Collins2004} (recalled as~\cite[Theorem~1, p.~136]{Collins2008}), $L_i \cap L_{i+1}$ is either $F(\mathcal{S}_1 \cap \mathcal{S}_2)$ or the free product of $F(\mathcal{S}_1 \cap \mathcal{S}_2)$ with a cyclic group; since $L_i$ is torsion-free, $\rk(L_i \cap L_{i+1}) \le (e - 1)m_0 + 1$. By~(1) applied at $p = i + d$ and $p = i + e$ (noting $e \ge 1, d \ge e$), both $y_i^\ell = x_{i+d}^k$ and $x_{i+e}^k = y_{i+e-d}^\ell$ belong to $L_i \cap L_{i+1}$. Viewing $H := L_i \cap L_{i+1}$ inside $L_i = G_i * G_{i+1} * \cdots * G_{i+e-1}$, Kurosh's subgroup theorem~\cite[Chapter~IV, Theorem~1.10]{LyndonSchupp1977} exhibits $(H \cap G_i) * G_{i+1} * \cdots * G_{i+e-1}$ as a free factor of $H$. Since $1 \neq y_i^\ell \in H \cap G_i$ gives $\rk(H \cap G_i) \ge 1$ and $\sum_{p=i+1}^{i+e-1} \rk(G_p) = (e - 1)m_0$, comparing with $\rk(H) \le (e - 1)m_0 + 1$ forces $\rk(H \cap G_i) = 1$ and trivializes all remaining Kurosh factors. Because $y_i$ is indivisible in $G_i$, $H \cap G_i = \gen{y_i^{c_L}}$ for a positive divisor $c_L \mid |\ell|$ (independent of $i$ by equivariance under $\sigma$). Applying Kurosh symmetrically inside $L_{i+1} = G_{i+1} * \cdots * G_{i+e}$ using $1 \neq x_{i+e}^k \in H \cap G_{i+e}$ gives the second decomposition with $c_R \mid |k|$.

For clarity, the simultaneous free-factor assertion used here and below follows directly from covering graphs. Realize the free product by a central vertex joined to each basis rose by its own stem and take the connected based cover for $H$. For each rose use the component over it reached by the lift of its stem from the basepoint, together with that stem. The resulting subgraphs meet only at the central basepoint and represent precisely the intersections with the individual factors. Extending a spanning tree of their union to a spanning tree of the cover proves the assertion.
(3) Observe that in any free product $A_0 * \cdots * A_{e-1}$, two factor-wise subgroups $P_0 * \cdots * P_{e-1}$ and $Q_0 * \cdots * Q_{e-1}$ ($P_s, Q_s \le A_s$) intersect as $(P_0 \cap Q_0) * \cdots * (P_{e-1} \cap Q_{e-1})$ by uniqueness of reduced free-product normal form. We prove the claimed form of $J_j$ in $L_j$ for $0 \le j \le e$ by induction on $j$, the base $j = 0$ being $J_0 = L_0$. If $0 \le j < e$ and $J_j = G_j * \cdots * G_{e-1} * (*_{p=e}^{e+j-1} C_p)$ in $L_j$ ($\rk(C_p) = 1$), intersecting factor-by-factor inside $L_j$ with $L_j \cap L_{j+1} = \gen{y_j^{c_L}} * G_{j+1} * \cdots * G_{e+j-1}$ gives $J_{j+1} = \gen{y_j^{c_L}} * G_{j+1} * \cdots * G_{e-1} * (*_{p=e}^{e+j-1} C_p)$, of rank $(e - 1 - j)m_0 + j + 1$. By~(1), for each $e \le p \le e + j$ we have $p - d - e + 1 \le 2e - 1 - d - e + 1 = e - d \le 0$ and $j + 1 \le e \le p$, so $x_p^k \in J_{j+1} \cap G_p$. Applying Kurosh to $J_{j+1} \le L_{j+1} = G_{j+1} * \cdots * G_{e+j}$, the shared factors $G_{j+1}, \dots, G_{e-1}$ and the $j + 1$ nontrivial subgroups $J_{j+1} \cap G_p \ni x_p^k$ ($e \le p \le e + j$) exhaust $\rk(J_{j+1}) = (e - 1 - j)m_0 + j + 1$, forcing each $J_{j+1} \cap G_p$ to be cyclic in $\gen{x_p}$ with trivial remainder. At $j = e$, $\rk(J_e) = e$; since $y_q^\ell = x_{q+d}^k \in J_e \cap G_q$ for $0 \le q < e$ (as $q + d - d - e + 1 \le 0$ and $q + d \ge d \ge e$), Kurosh inside $L_0 = G_0 * \cdots * G_{e-1}$ expresses $J_e$ as $*_{q=0}^{e-1} (J_e \cap G_q)$ with each $J_e \cap G_q \le \gen{y_q}$ cyclic.

(4) Suppose $x \neq y$, so $\gen{x_e} \cap \gen{y_e} = \{1\}$ in $G_e$, and assume for contradiction $d > e$. Factor-wise intersection of $J_e = *_{p=e}^{2e-1} C_p$ ($C_p \le \gen{x_p}$) with $L_e \cap L_{e+1} = \gen{y_e^{c_L}} * G_{e+1} * \cdots * G_{2e-1}$ inside $L_e$ replaces the $G_e$-factor by $C_e \cap \gen{y_e^{c_L}} = \{1\}$, giving $\rk(J_{e+1}) = e - 1$. Yet for $0 \le q < e$, $d \ge e + 1$ implies $q + d \ge e + 1$, so $y_q^\ell = x_{q+d}^k \in J_{e+1}$ for all $0 \le q < e$. In the decomposition of $J_e$ inside $L_0$ from part~(3), these powers are nonzero powers of generators of the $e$ separate cyclic free factors. Their images in $(J_e)\ab\otimes\Q$ are therefore linearly independent. The image of $(J_{e+1})\ab\otimes\Q$ in this space has dimension at least $e$, contradicting $\rk(J_{e+1})=e-1$. Hence $e=d$.

Now suppose $x = y$. For any $p \in \Z$ and integer $N \ge 1$, iterating $x_s^\ell = x_{s+d}^k$ forward and backward gives $x_p^{\ell^N} = x_{p + N d}^{k^N} \in L_{p + N d}$ and $x_p^{k^N} = x_{p - N d}^{\ell^N} \in L_{p - N d - e + 1}$, so $x_p^{(k\ell)^N}$ belongs to both $L_{p - N d - e + 1}$ and $L_{p + N d}$ and therefore to every finite intersection $J_j$ once $N$ is sufficiently large. For $j \ge e$, intersecting $J_j = *_{p=j}^{j+e-1} \gen{x_p^{b_{j, p}}}$ factor-wise in $L_j$ with $L_j \cap L_{j+1} = \gen{x_j^{c_L}} * G_{j+1} * \cdots * G_{j+e-1}$ yields $J_{j+1} = \gen{x_j^{\lcm(b_{j,j}, c_L)}} * (*_{p=j+1}^{j+e-1} \gen{x_p^{b_{j,p}}})$ of rank $e$; applying Kurosh inside $L_{j+1}$ and inside $L_0$ (using the nontrivial powers of $x_p$ present in $J_{j+1}$ at every coordinate) gives both rank-$e$ coordinate decompositions.
\end{proof}

\begin{lemma}[Endpoint power relation and elimination of interior factors]\label{lem:endpoint-power}
Under the hypotheses of Lemma~\ref{lem:adjacent-windows}, there exists a nonzero integer $c \in \Z \setminus \{0\}$ such that $x_e^k = y_0^c$ in $B_0$ (with $c = \ell$ whenever $e = d$, and with $e \mid d$, $d/e$ odd, and $c = -k$ whenever $x = y$ and $\ell = -k$). Consequently, no basis letter from the interior factors $G_1, \dots, G_{e-1}$ occurs in $r_0$, so $r_0 \in G_0 * G_e$.
\end{lemma}

\begin{proof}
If $x \neq y$, Lemma~\ref{lem:adjacent-windows}(4) gives $e = d$, so $x_e^k = y_0^\ell$ holds in $K_T$ and hence in the embedded subgroup $B_0$ with $c = \ell$. Assume now $x = y$, so $k \neq \ell$ (as $[U] \neq [V]$), and divide into the two possibilities $|k| \neq |\ell|$ and $\ell = -k$.

\emph{Case 1: $|k| \neq |\ell|$.} Set $W := x_e^k \in K_T$. By Lemma~\ref{lem:adjacent-windows}(1) at $p = e$, $W \in J_e \le F(x_0, \dots, x_{e-1}) \le L_0$. Shifting $x_d^k = x_0^\ell$ by $\sigma^e$ gives $\sigma^d(W) = x_{e+d}^k = x_e^\ell$, and raising to the $k$-th power yields
\[
W^\ell = x_e^{k\ell} = \sigma^d(W)^k.
\]
Here $W^\ell \in L_0$ and $\sigma^d(W)^k \in \sigma^d(L_0) = L_d$, so cutting the line places $W^\ell = \sigma^d(W)^k$ in $J_d = \bigcap_{i=0}^d L_i$. Write the reduced syllable form of $W^\ell$ in $F(x_0, \dots, x_{e-1})$ as $W^\ell = x_{j_1}^{c_1} \cdots x_{j_r}^{c_r}$ ($r \ge 1$, $0 \le j_\mu < e$, $j_\mu \neq j_{\mu+1}$, $c_\mu \neq 0$). By Lemma~\ref{lem:adjacent-windows}(4) at $j = d \ge e$, each syllable $z_\mu := x_{j_\mu}^{c_\mu}$ belongs to $J_d \subseteq L_d$. Since $z_\mu^\ell = (x_{j_\mu}^\ell)^{c_\mu} = x_{j_\mu + d}^{c_\mu k}$ in the free group $L_d$ and $x_{j_\mu + d} \in G_{j_\mu + d} \subseteq L_d$ is indivisible, $z_\mu$ commutes with $x_{j_\mu + d}^{c_\mu k} \neq 1$ in $L_d$ and therefore lies in $\gen{x_{j_\mu + d}}$, forcing $\ell \mid c_\mu k$ and $z_\mu = x_{j_\mu + d}^{c_\mu k / \ell}$ in $L_d$. Consequently, $W^\ell = x_{j_1 + d}^{c_1 k / \ell} \cdots x_{j_r + d}^{c_r k / \ell}$ is already in reduced syllable form in $F(x_d, \dots, x_{d+e-1}) \le L_d$, so its syllable count $r = \syl(W^\ell)$ equals the syllable count of $\sigma^d(W)^k$, namely $\syl(W^k)$. Applying the exact same argument to $(W^m)^\ell = \sigma^d(W^m)^k \in J_d$ for every integer $m \ge 1$ shows $\syl(W^{m\ell}) = \syl(W^{mk})$ for all $m \ge 1$.

Conjugate $W$ in $F(x_0, \dots, x_{e-1})$ as $W = P W_0 P^{-1}$ where $W_0$ has minimal syllable length $s_0 \ge 1$. If $s_0 \ge 2$, the first and last syllables of $W_0$ use distinct coordinates, so $\lim_{m \to \infty} \syl(W^{m q})/m = |q| s_0$ for $q \in \{\ell, k\}$, forcing $|\ell| s_0 = |k| s_0$ contrary to $|k| \neq |\ell|$. Thus $s_0 = 1$, i.e.\ $W = P x_q^c P^{-1}$ ($0 \le q < e$, $c \neq 0$) in reduced syllable form. If $P$ were nonempty with first syllable $x_{p_1}^{u_1}$ ($u_1 \neq 0$), comparing first syllables of $W^\ell$ (rescaled to $x_{p_1 + d}^{u_1 k / \ell}$) and $\sigma^d(W)^k$ ($x_{p_1 + d}^{u_1}$) in $L_d$ would give $u_1 k / \ell = u_1$ and hence $k = \ell$, a contradiction. Therefore $P = 1$ and $x_e^k = W = x_q^c$ ($0 \le q < e$). If $1 \le q < e$, both $x_q$ and $x_e$ would lie in distinct free factors of the embedded free product $L_1 = G_1 * \cdots * G_e$, which is impossible; thus $q = 0$ and $x_e^k = x_0^c$ in $B_0$.

\emph{Case 2: $\ell = -k$.} Put $D' := \bigcap_{i \in \Z} L_i \le K_T$. For every $p \in \Z$ and $N \in \Z$, $x_p^k = x_{p + N d}^{(-1)^N k} \in L_{p + N d}$, so cutting the line shows $x_p^k \in D'$ for all $p \in \Z$. For each $M \ge e$, Lemma~\ref{lem:adjacent-windows}(4) applied to $I_M^+ = \bigcap_{i=0}^M L_i$ (in $L_0$ and in $L_M$) and $I_M^- = \sigma^{-M}(I_M^+) = \bigcap_{i=-M}^0 L_i$ (in $L_0$) shows that $I_M^- \cap I_M^+ = \bigcap_{i=-M}^M L_i = *_{q=0}^{e-1} \gen{x_q^{d_{M, q}}}$ in $L_0$, with positive exponents $d_{M, q} \mid d_{M+1, q} \mid |k|$ (since $x_q^k \in D'$). These bounded divisor chains stabilize to $D' = *_{q=0}^{e-1} \gen{x_q^{d_q}}$ in $L_0$. Because $\sigma(D') = D'$ gives $D' = *_{q=1}^e \gen{x_q^{d_{q-1}}}$ in $L_1$, comparing $D' \cap G_q$ for $1 \le q < e$ forces $d_0 = \cdots = d_{e-1} =: b' > 0$ ($b' \mid |k|$).

Set $z_p := x_p^{b'}$ for $p \in \Z$, so $D'$ is free of rank $e$ on $(z_0, \dots, z_{e-1})$ and $\sigma \in \Aut(D')$ satisfies $\sigma(z_p) = z_{p+1}$. In $D'$, $(\sigma^d(z_p))^{k/b'} = x_{p+d}^k = x_p^{-k} = (z_p^{-1})^{k/b'}$, so unique extraction of nonzero roots in the free group $D'$ yields $\sigma^d(z_p) = z_p^{-1}$ for all $p \in \Z$. In particular, $\sigma^{2d} = \mathrm{id}_{D'}$, and $\sigma^d$ agrees on the basis $(z_0, \dots, z_{e-1})$---hence on all of $D'$---with the basis-inversion automorphism $\iota \in \Aut(D')$ defined by $\iota(z_q) = z_q^{-1}$ ($0 \le q < e$). Evaluating on $W_* := \sigma(z_{e-1}) = z_e \in D'$, we have $\iota(W_*) = \sigma^d(z_e) = z_e^{-1} = W_*^{-1}$; writing $W_* = z_{i_1}^{a_1} \cdots z_{i_r}^{a_r}$ in reduced syllable form, $z_{i_1}^{-a_1} \cdots z_{i_r}^{-a_r} = z_{i_r}^{-a_r} \cdots z_{i_1}^{-a_1}$ shows that $W_*$ is a palindrome. Paired symmetric syllables contribute even exponent sums, so at most the middle syllable of $W_*$ can have odd exponent, meaning the last column of the abelianized matrix $M_\sigma \in \GL_e(\Z)$ has at most one odd entry. Since columns $1, \dots, e - 1$ of $M_\sigma$ are the shift vectors $e_2, \dots, e_e$, invertibility modulo $2$ forces $M_\sigma \bmod 2$ to be the cyclic permutation matrix of $(1\;2\;\cdots\;e)$, of order $e$ in $\GL_e(\Z/2\Z)$. Because $M_\sigma^d = -I_e \equiv I_e \pmod{2}$, it follows that $e \mid d$.

Writing $M_\sigma^e = I_e + 2 B$ ($B \in M_e(\Z)$) gives $M_\sigma^{2e} = I_e + 4(B + B^2) \equiv I_e \pmod{4}$, while $(M_\sigma^{2e})^{d/e} = M_\sigma^{2d} = I_e$. The level-four case of the congruence argument of Minkowski~\cite{Minkowski1887} shows that $\ker(\GL_e(\Z) \to \GL_e(\Z/4\Z))$ is torsion-free: if $C = I_e + 2^s A$ ($s \ge 2$, $A \not\equiv 0 \pmod{2}$) had prime order $p$, then in $C^p - I_e = p 2^s A + \sum_{j=2}^p \binom{p}{j} 2^{js} A^j$ the linear term has $2$-adic valuation $s$ (if $p$ is odd) or $s + 1$ (if $p = 2$), strictly smaller than $j s \ge 2s$ ($s \ge 2$) for all $j \ge 2$, a contradiction. Thus $M_\sigma^{2e} = I_e$, so $\sigma^{2e}$ lies in the Torelli subgroup $\IA(D') = \ker(\Aut(D') \to \GL_e(\Z))$ and has finite order dividing $d/e$. We verify torsion-freeness of $\IA(D')$ using the power-series construction of Magnus~\cite{Magnus1935}. Under the Magnus embedding $\mu \colon D' \to \Z\langle\!\langle Z_0, \dots, Z_{e-1}\rangle\!\rangle^\times$, $z_q \mapsto 1 + Z_q$ (which is injective because for any nonempty reduced syllable word $z_{i_1}^{a_1} \cdots z_{i_r}^{a_r}$, $i_\nu \neq i_{\nu+1}$ prevents repeated adjacent variables in $Z_{i_1} \cdots Z_{i_r}$, forcing its coefficient to come solely from the linear terms $a_\nu Z_{i_\nu}$ and equal $\prod_{\nu=1}^r a_\nu \neq 0$), a nonidentity $\phi \in \IA(D')$ of order $q \ge 1$ would have a least homogeneous degree $m \ge 2$ with $\mu(\phi(z_j)) = 1 + Z_j + P_j + O(\deg > m)$ (each $P_j$ homogeneous of degree $m$, with $P_j \neq 0$ for some $j$). Substitution sends every $Z_i$ to $Z_i+P_i$ modulo degrees above $m$, so fixes each $P_j$ modulo those degrees. Iterating gives $\mu(\phi^q(z_j)) = 1 + Z_j + q P_j + O(\deg > m) \neq 1 + Z_j$. Therefore $\sigma^{2e} = \mathrm{id}_{D'}$. If $d/e$ were even, $\sigma^d = (\sigma^{2e})^{d/(2e)} = \mathrm{id}_{D'}$ would contradict $\sigma^d(z_0) = z_0^{-1} \neq z_0$; hence $d/e$ is odd and $\sigma^e = \sigma^d = \iota$ on $D'$. Raising $z_e = \sigma^e(z_0) = z_0^{-1}$ to $k/b'$ gives $x_e^k = x_0^{-k}$ in $B_0$ ($c = -k$).

Finally, in every case $1 \neq x_e^k y_0^{-c} \in G_0 * G_e$ vanishes in $B_0 = F\bigl(\bigsqcup_{p=0}^e \mathcal{A}_p\bigr)/\Ncl{r_0}$; by Magnus's Freiheitssatz, no letter of $\bigsqcup_{p=1}^{e-1} \mathcal{A}_p$ can appear in the cyclically reduced relator $r_0$, so $r_0 \in G_0 * G_e$.
\end{proof}

\section{Character restriction, cyclic transport, and disjointness}\label{sec:transport}

To pass from $r_0 \in G_0 * G_e$ to the two-letter subgroup $\gen{y_0} * \gen{x_e}$, we establish a general cyclic-restriction lemma for two-factor free products of free groups.

\begin{lemma}[Character restriction to cyclic directions]\label{lem:cyclic-restriction}
Let $A$ and $B$ be free groups, let $r \in A * B$ be cyclically reduced in the free product $A * B$ and involve both factors, and let $a_0 \in A \setminus \{1\}$ and $b_0 \in B \setminus \{1\}$ satisfy $a_0 = b_0$ in $(A * B) / \Ncl{r}_{A * B}$, with at least one of $[a_0] \in A\ab$ or $[b_0] \in B\ab$ nonzero. Let $A' \le A$ be the subgroup generated by $a_0$ together with all $A$-syllables of $r$, and let $B' \le B$ be the subgroup generated by $b_0$ together with all $B$-syllables of $r$. Then $A'$ and $B'$ are infinite cyclic, and $a_0 = b_0$ already holds in $(A' * B') / \Ncl{r}_{A' * B'}$.
\end{lemma}

\begin{proof}
By Nielsen--Schreier, $A'$ and $B'$ are finitely generated free groups; choose free bases $\mathcal{X}_{A'}$ and $\mathcal{X}_{B'}$ for them. Because $r$ is cyclically reduced in $A * B$ and involves both factors, up to cyclic rotation $r = u_1 v_1 \cdots u_m v_m$ ($m \ge 1$, $u_\nu \in A' \setminus \{1\}$, $v_\nu \in B' \setminus \{1\}$). Writing each $u_\nu$ freely reduced in $\mathcal{X}_{A'}$ and each $v_\nu$ freely reduced in $\mathcal{X}_{B'}$, strict alternation between disjoint alphabets ensures that $r$ is cyclically reduced in $F(\mathcal{X}_{A'} \sqcup \mathcal{X}_{B'}) = A' * B'$ and involves letters from both $\mathcal{X}_{A'}$ and $\mathcal{X}_{B'}$. By Magnus's Freiheitssatz, both $A'$ and $B'$ embed injectively into $Q' := (A' * B') / \Ncl{r}_{A' * B'}$. By the universal property of group pushouts, $(A * B) / \Ncl{r}_{A * B} \cong A *_{A'} Q' *_{B'} B$; since all four attaching homomorphisms $A' \hookrightarrow A$, $A' \hookrightarrow Q'$, $B' \hookrightarrow Q'$, $B' \hookrightarrow B$ are injective, $Q'$ embeds injectively into $(A * B) / \Ncl{r}_{A * B}$, so $a_0 = b_0$ already holds in $Q'$. Moreover, since $A' \hookrightarrow A$ and $B' \hookrightarrow B$ map $([a_0]_{A'}, [b_0]_{B'})$ to $([a_0]_A, [b_0]_B) \neq (0, 0)$, at least one of $[a_0]_{A'}, [b_0]_{B'}$ is nonzero in $(A')\ab \oplus (B')\ab$.

Suppose for contradiction that $\rk(B') \ge 2$. Because $(B')\ab \cong \Z^{\rk(B')}$ and $\Z[b_0]_{B'}$ has rank at most $1$, there exists a nonzero homomorphism $\chi \colon B' \to \Z$ such that $\chi(b_0) = 0$. Extend $\chi$ to $\tilde{\chi} \colon A' * B' \to \Z$ by $\tilde{\chi}|_{A'} = 0$. Since $a_0 b_0^{-1} \in \Ncl{r}_{A' * B'}$ has nonzero abelianization $([a_0]_{A'}, -[b_0]_{B'})$ in $(A')\ab \oplus (B')\ab$, Lemma~\ref{lem:orientation} gives $([a_0]_{A'}, -[b_0]_{B'}) = m_* [r]$ with $m_* \neq 0$, whence $m_* \tilde{\chi}(r) = \tilde{\chi}(a_0 b_0^{-1}) = 0 - \chi(b_0) = 0$ and $\tilde{\chi}(r) = 0$. Furthermore, because $B' = \gen{b_0, v_1, \dots, v_m}$, $\chi(b_0) = 0$, and $\chi \neq 0$, at least one syllable $v_{\nu_0}$ satisfies $\chi(v_{\nu_0}) \neq 0$.

Form $P := B' * (*_{j \in \Z} A'_j)$ with copies $A'_j$ of $A'$, let $\alpha_S \in \Aut(P)$ fix $B'$ pointwise and shift $a_j \mapsto a_{j+1}$ on $*_{j \in \Z} A'_j$, and define $\theta \colon A' * B' \to P \rtimes_{\alpha_S} \gen{S}$ by $\theta(a) = (a)_0 \in A'_0$ ($a \in A'$) and $\theta(b) = b S^{\chi(b)}$ ($b \in B'$; a homomorphism because $S$ centralizes $B'$). Put $s_1 = 0$ and $s_{\nu + 1} = \sum_{\mu = 1}^\nu \chi(v_\mu)$ ($1 \le \nu \le m$), noting $s_{m+1} = \tilde{\chi}(r) = 0$. Pushing powers of $S$ rightwards yields
\[
\tilde{r} := \theta(r) = (u_1)_{s_1} v_1 (u_2)_{s_2} v_2 \cdots (u_m)_{s_m} v_m \in P.
\]
Strict alternation between $A'_{s_\nu} \setminus \{1\}$ and $B' \setminus \{1\}$ keeps $\tilde{r}$ cyclically reduced in the free basis of $P$, and $\chi(v_{\nu_0}) = s_{\nu_0 + 1} - s_{\nu_0} \neq 0$ implies $j_{\min} := \min_\nu s_\nu < \max_\nu s_\nu =: j_{\max}$, so the $A'$-support width $w_* = j_{\max} - j_{\min}$ is at least $1$. Shifting $\tilde{r}_0 = \alpha_S^{-j_{\min}}(\tilde{r})$, the quotient $P / N_{\tilde{r}}$ by $N_{\tilde{r}} = \Ncl{\{\alpha_S^q(\tilde{r}_0) : q \in \Z\}}_P$ is the iterated amalgamated line of one-relator window groups $W_q = (B' * A'_q * \cdots * A'_{q + w_*}) / \Ncl{\alpha_S^q(\tilde{r}_0)}$ along overlaps $O_q = B' * A'_q * \cdots * A'_{q + w_* - 1}$, which embed injectively into $W_{q-1}$ and $W_q$ by the Freiheitssatz. Hence $B' * A'_0 \subseteq O_0$ embeds injectively into $P / N_{\tilde{r}} \subseteq (P / N_{\tilde{r}}) \rtimes \gen{S} =: \overline{Q}$. Composing $\theta$ with $P \rtimes \gen{S} \twoheadrightarrow \overline{Q}$ kills $r$, so it factors through $Q'$, yet maps $a_0 \mapsto (a_0)_0 \in A'_0 \setminus \{1\}$ and $b_0 \mapsto b_0 S^0 = b_0 \in B' \setminus \{1\}$, which are unequal in the embedded free product $B' * A'_0 \hookrightarrow \overline{Q}$, contradicting $a_0 = b_0$ in $Q'$. Thus $\rk(B') = 1$ (since $b_0 \neq 1$), and by exact symmetry $\rk(A') = 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:separated} and Corollary~\ref{cor:opposite-prime-power}]
Part~(3) (width $e = 0$) was proved at the start of Section~\ref{sec:windows}. Let $r_0 \in G_0 * G_e$ represent any positive-width normal root ($1 \le e \le d$), so by Lemma~\ref{lem:endpoint-power} $x_e^k = y_0^c$ in $(G_0 * G_e)/\Ncl{r_0}$ for some $c \neq 0$ (with $c = \ell$ if $e = d$). Notice that $[x_e^k] \in (G_e)\ab$ and $[y_0^c] \in (G_0)\ab$ cannot both vanish: if both vanished, torsion-freeness of $G\ab$ and $k, c \neq 0$ would give $[x] = 0$ and $[y] = 0$ in $G\ab$, forcing $[U] = k[x] = 0 = \ell[y] = [V]$ contrary to $[U] \neq [V]$. Applying Lemma~\ref{lem:cyclic-restriction} to $A = G_e$, $B = G_0$, $a_0 = x_e^k$, $b_0 = y_0^c$ shows that the subgroups $A' \le G_e$ and $B' \le G_0$ generated by the syllables of $r_0$ and the marks are cyclic. Since $x_e, y_0$ are indivisible and $x_e^k \in A'$, $y_0^c \in B'$, we have $A' \le \gen{x_e}$ and $B' \le \gen{y_0}$, so $r_0 = \tilde{r}(x_e, y_0)$ for a cyclically reduced word $\tilde{r}(X, Y) \in F(X, Y)$ involving both $X$ and $Y$. Pushing out $(\gen{x_e} * \gen{y_0})/\Ncl{r_0}$ with $G_e$ along $\gen{x_e}$ and $G_0$ along $\gen{y_0}$ embeds $Q_* := F(X, Y)/\Ncl{\tilde{r}(X, Y)}$ injectively into $B_0$.

If $x \neq y$, then $e = d$ and $c = \ell$, so $X^k = Y^\ell$ holds in $Q_*$ (necessity), and conversely substituting $(X, Y) \mapsto (x_d, y_0)$ into any normal root of $X^k Y^{-\ell}$ yields a normal root of $u = x_d^k y_0^{-\ell}$ (sufficiency).

Suppose now $x = y$. In $K_T$, each translate $r_i = \tilde{r}(x_{i+e}, x_i)$ uses only indices congruent modulo $e$. Thus $(*_{i \in \Z} \gen{x_i}) / \Ncl{\{r_i : i \in \Z\}}$ is the free product $*_{\rho=0}^{e-1} C_\rho$ over residue classes modulo $e$, where each $C_\rho$ is the amalgamated line
\[
\begin{aligned}
C_\rho &= \cdots *_{\gen{x_{\rho + j e}}} Q_{\rho, j} *_{\gen{x_{\rho + (j+1)e}}} \cdots, \\
Q_{\rho, j} &= \gen{x_{\rho+(j+1)e}, x_{\rho+j e} \mid \tilde{r}(x_{\rho+(j+1)e}, x_{\rho+j e}) = 1} \cong Q_*,
\end{aligned}
\]
along the embedded cyclic groups $\gen{x_{\rho+j e}}$ (injective by the Freiheitssatz), and amalgamating each $G_i$ along $\gen{x_i}$ embeds $*_{\rho=0}^{e-1} C_\rho$ injectively into $K_T$. Since $x_d^k = x_0^\ell$ ($k, \ell \neq 0$) holds in $*_{\rho=0}^{e-1} C_\rho$ with $x_0 \in C_0$ and $x_d \in C_{d \bmod e}$, we must have $e \mid d$; put $r' = d/e \ge 1$.

In $Q_* = F(X, Y)/\Ncl{\tilde{r}(X, Y)}$, consider the relation subgroup $\mathcal{L} := \{(a, b) \in \Z^2 : X^a = Y^b \text{ in } Q_*\}$. By Lemma~\ref{lem:endpoint-power}, $(k, c) \in \mathcal{L} \setminus \{(0, 0)\}$, while injectivity of $\gen{X} \hookrightarrow Q_*$ and $\gen{Y} \hookrightarrow Q_*$ implies that $(a, 0) \in \mathcal{L} \Rightarrow a = 0$ and $(0, b) \in \mathcal{L} \Rightarrow b = 0$. Hence first-coordinate projection embeds $\mathcal{L}$ into $\Z$ with nonzero image, so $\mathcal{L} = \Z \cdot (A_0, B_0)$ with $A_0 > 0, B_0 \neq 0$. Write $(A_0, B_0) = c'(v, w)$ with $c' = \gcd(A_0, |B_0|) > 0$, $v = A_0/c' > 0$, $w = B_0/c' \neq 0$, and $\gcd(v, |w|) = 1$. Cutting the finite amalgamated chain
\[
Q_{0, 0} *_{\gen{x_e}} Q_{0, 1} *_{\gen{x_{2e}}} \cdots *_{\gen{x_{(r'-1)e}}} Q_{0, r'-1} \hookrightarrow C_0
\]
successively at the shared cyclic subgroups $\gen{x_{(r'-1)e}}, \dots, \gen{x_e}$ shows that $x_{r' e}^k = x_0^\ell$ holds if and only if each incoming exponent $k_j := k (w/v)^j$ ($0 \le j < r'$) is an integer divisible by $c' v$ and $k_{r'} = k(w/v)^{r'} = \ell$. From $k w^{r'} = \ell v^{r'}$ with $v > 0$ and $\gcd(v^{r'}, |w|^{r'}) = 1$, we obtain $k = s v^{r'}$ and $\ell = s w^{r'}$, where $|s| = \gcd(|k|, |\ell|) = g$ and $\sgn(s) = \sgn(k v^{r'}) = \sgn(k)$, matching $s = \sgn(k) g$ in Theorem~\ref{thm:separated}(2). With $k = s v^{r'}$, the divisibility $c' v \mid k_j = s v^{r'-j} w^j$ becomes $c' \mid s v^{r'-1-j} w^j$ for all $0 \le j < r'$. Taking $j = 0$ gives $c' \mid s v^{r'-1}$, and taking $j = r' - 1$ gives $c' \mid s w^{r'-1}$; since $\gcd(v^{r'-1}, w^{r'-1}) = 1$, it follows that
\[
c' \;\mid\; \gcd(s v^{r'-1},\, s w^{r'-1}) = |s|.
\]
Therefore $(s v, s w) = (s / c') \cdot c'(v, w) \in \mathcal{L}$, meaning that $\tilde{r}(X, Y)$ is a normal root of $X^{s v} Y^{-s w}$ in $F(X, Y)$. Conversely, if $X^{s v} = Y^{s w}$ in $Q_*$, then for every $0 \le j < r'$ we have $k_j = (v^{r'-1-j} w^j)(s v)$, giving
\[
x_{(r'-j)e}^{k_j} = x_{(r'-j-1)e}^{(v^{r'-1-j} w^j)(s w)} = x_{(r'-j-1)e}^{k_{j+1}},
\]
which telescopes in increasing order of $j$ across all $r'$ edges to $x_d^k = x_0^\ell$. (Retaining the common factor $s$ in $(s v, s w)$ is indispensable: testing rational slope alone fails already for $d = 2, e = 1, k = 4, \ell = 1$, where $x_1^4 = x_0^2$ has slope $1/2$ yet sending every $x_i$ to the generator of $\Z/2\Z$ kills $x_1^4 x_0^{-2}$ while mapping $x_2^4 x_0^{-1}$ to the nontrivial element.)

To verify injectivity and disjointness in~(1) and~(2), choose each representative $\tilde r(X,Y)$ cyclically reduced in $\gen{X}*\gen{Y}$. Indeed a normal root of $X^M Y^{-N}$ ($MN\ne0$) has nonzero exponent sums in both letters by $(M,-N)=b[\tilde r]$. After free cyclic reduction, rotate to a boundary between an $X$-block and a $Y$-block so the first and last syllables have different types. Changing representatives commutes with substitution up to conjugacy and inversion. Substituting $(X, Y) \mapsto (x_e, y_0)$ ($e > 0$) produces an alternating word in $G_e \setminus \{1\}$ and $G_0 \setminus \{1\}$, already cyclically reduced in $*_{i \in \Z} G_i$ with factor support $\{0, e\}$. If $g \, \tilde{r}_1(x_{e_1}, y_0) \, g^{-1} = \tilde{r}_2(x_{e_2}, y_0)^\epsilon$ ($\epsilon \in \{\pm 1\}$, $g = h T^q$ with $h \in *_{i \in \Z} G_i$), comparing factor supports of conjugate cyclically reduced words in $*_{i \in \Z} G_i$ forces $\{q, q + e_1\} = \{0, e_2\}$, hence $q = 0$ and $e_1 = e_2 =: e$. For cyclically reduced words of at least two syllables, conjugacy in $*_{i\in\Z}G_i$ is cyclic permutation of syllables~\cite[Chapter~IV, Theorem~1.4]{LyndonSchupp1977}, which pulls back along the injective power maps $p \mapsto x_e^p$ and $p' \mapsto y_0^{p'}$ to a cyclic permutation of $(X, Y)$-syllables between $\tilde{r}_1(X, Y)$ and $\tilde{r}_2(X, Y)^\epsilon$, proving injectivity on unoriented classes at each fixed $(e, M, N)$. Finally, when $x = y$ and $r' = d/e$ is even with $k \ell > 0$, the two possible pairs $(v, +|w|)$ and $(v, -|w|)$ at width $e$ yield disjoint classes because for any root $\tilde{r}$ of $X^{s v} Y^{-s w}$, $(s v, -s w) = b([\tilde{r}]_X, [\tilde{r}]_Y)$ determines the unoriented-conjugacy-invariant signed ratio $[\tilde{r}]_Y / [\tilde{r}]_X = -w / v$, and $-|w|/v \neq +|w|/v$.

For~(4), given $(d, U, V)$ in expanded length $L_{\mathrm{in}} = 2d + |U| + |V|$, freely reduce $U$ and $V$ in $O(|U| + |V|)$ steps, write $U = P U_0 P^{-1}$ and $V = Q V_0 Q^{-1}$ with cyclically reduced $U_0, V_0 \neq 1$, and find the smallest string periods $n_0 \mid |U_0|$ and $n_1 \mid |V_0|$; then $x = P \, U_0[0:n_0] \, P^{-1}$ (already freely reduced) and $k = |U_0|/n_0 \le |U|$, and similarly $y = Q \, V_0[0:n_1] \, Q^{-1}$, $\ell = |V_0|/n_1 \le |V|$, replacing $(y, \ell)$ by $(x, -\ell)$ if $y = x^{-1}$. Trial division over $e \mid d$ ($e \le d \le L_{\mathrm{in}}$), integer powering checks $s v^{d/e} = k$ and $s w^{d/e} = \ell$ ($v \le |k| \le |U|$, $|w| \le |\ell| \le |V|$), and calls to Theorem~\ref{thm:independent}(2) with terminal programs for $x_e = T^e x T^{-e}$ and $y_0$ (of size $O(d + |x| + |y|) = O(L_{\mathrm{in}})$) run in deterministic time bounded by a fixed polynomial in $L_{\mathrm{in}}$. All powers tested here have bit length $O(L_{\mathrm{in}}\log(L_{\mathrm{in}}+1))$. Under the independent-abelianizations promise there is nothing to add. Under the cyclic-base promise trial division of $g$ and writing the indicated powers of $x$ also take polynomial time. We require no decision procedure for the rank of an unspecified ambient alphabet.

Corollary~\ref{cor:opposite-prime-power} follows immediately from Theorem~\ref{thm:separated}(2)--(3) and Theorem~\ref{thm:independent}(3): for $\ell = -k$, $g = |k|$ and $s = k$, so $k = k v^r$ ($v > 0$) forces $v = 1$, and $-k = k w^r$ ($k \neq 0$) becomes $w^r = -1$, which has an integer solution if and only if $r = d/e$ is odd (namely $w = -1$). Such divisors $e \mid d$ correspond bijectively via $r = d/e$ to the positive divisors of $d_{\mathrm{odd}}$, each contributing $N(k, -k) = N(|k|, |k|)$.
\end{proof}

\section{Worked fold calculations and separated-word examples}\label{sec:examples}

We illustrate the exact role of the finite-interval fold test, relator extraction on $\Lambda_{D+1}$, and non-unit multi-step cyclic transport on three concrete examples.

\begin{example}[Spurious index-passing markings at $(m, n) = (8, 9)$]\label{ex:eight-nine}
Take $(m, n) = (8, 9)$, which are coprime, so $a = 9$ and $b = 8$. Among the strict divisor chains for $(8, 9)$, ten satisfy the edge index equations~\eqref{eq:edge-indices} (and no chain fails~\eqref{eq:edge-indices} here because $\gcd(8, 9) = 1$). However, two one-edge strict chains $\bigl((1, 3), (2, 1)\bigr)$ and $\bigl((1, 3), (4, 1)\bigr)$ fail the Stallings fold test on $\Lambda_D$, leaving $N(8, 9) = 8$ accepted unoriented classes ($16$ ordinary classes). Table~\ref{tab:eight-nine} displays their parameters.

\begin{table}[ht]
\centering
\caption{The two one-edge strict divisor chains for $(m, n) = (8, 9)$ ($a = 9, b = 8$) that satisfy~\eqref{eq:edge-indices} but fail the $\Lambda_D$ fold test.}\label{tab:eight-nine}
\begin{tabular}{@{}cccccccc@{}}
\toprule
Chain $\bigl((1, j_0), (i_1, 1)\bigr)$ & $H_0$ & $H_1$ & $E_0$ & $f$ & $D$ & $\lcm(a, E_0)$ & $\lcm(b, E_0)$ \\
\midrule
$\bigl((1, 3), (2, 1)\bigr)$ & $3$ & $2$ & $6$ & $2$ & $18$ & $18$ & $24$ \\
$\bigl((1, 3), (4, 1)\bigr)$ & $3$ & $4$ & $12$ & $6$ & $22$ & $36$ & $24$ \\
\bottomrule
\end{tabular}
\end{table}

In $\Lambda_D$ for a one-edge chain ($h = 1$), two distinct edges $q \neq q'$ in $\{0, \dots, D - 1\}$ share their left vertex and have the same image modulo $E_0$ in $\Delta$ if and only if $q \equiv q' \pmod{a}$ and $q \equiv q' \pmod{E_0}$, i.e.\ $\lcm(a, E_0) \mid (q - q')$; similarly, a fold at the right endpoint requires $\lcm(b, E_0) \mid (q - q')$. In both rows of Table~\ref{tab:eight-nine}, $\min\bigl(\lcm(a, E_0), \lcm(b, E_0)\bigr) \ge D$, so \emph{not a single fold} can occur on $\Lambda_D$, leaving $D > E_0$ distinct edges instead of an isomorphism onto $\Delta$. By contrast, for $(m, n) = (4, 15)$ all nine strict chains pass both~\eqref{eq:edge-indices} and the fold test, giving $N(4, 15) = 9$ and matching the sharp divisor-ceiling witness in~\cite{MemarzanjanyNormalRoots2026}.
\end{example}

\begin{example}[Two-edge fold extraction at $(m, n) = (6, 6)$ and $x_6^6 x_0^6$]\label{ex:six-six}
Take $(m, n) = (6, 6)$, so $g_0 = 6$ and $a = b = 1$. There are $14$ candidate strict divisor chains, of which $8$ fail~\eqref{eq:edge-indices} and all $6$ remaining chains pass the fold test, giving $N(6, 6) = 6$: four zero- or one-edge chains $\bigl((1, j), (j, 1)\bigr)$ ($j \in \{2, 3, 6\}$, plus $\bigl((1, 1)\bigr)$ at $j = 1$) represented by $X^j Y^{-j}$ ($j \mid 6$), together with two length-two chains $\bigl((1, 6), (2, 3), (6, 1)\bigr)$ and $\bigl((1, 6), (3, 2), (6, 1)\bigr)$.

Trace $\mathcal{C} = \bigl((1, 6), (2, 3), (6, 1)\bigr)$: here $(H_0, H_1, H_2) = (1, 1, 1)$ and $(E_0, E_1) = (2, 3)$, so $f = 1 + (2 + 3) - 3 = 3$ and $D = 1 + 1 + 3 - 1 = 4$. Because $a = b = 1$, $\Lambda_4$ consists of four paths $q \in \{0, 1, 2, 3\}$ of length $2$ sharing a single left vertex and a single right vertex. Folding left edges modulo $E_0 = 2$ merges middle vertices $0 \sim 2$ and $1 \sim 3$; folding right edges modulo $E_1 = 3$ merges middle vertices $0 \sim 3$, collapsing all four middle vertices into one and leaving $2$ left edges and $3$ right edges isomorphic to $\Delta$. Extending to $\Lambda_5$ ($q \in \{0, 1, 2, 3, 4\}$) and lifting the unique rank-decreasing fold produces, up to cyclic rotation and inversion,
\[
r_* = Y^{-3} X^2 Y^{-3} X^4.
\]
To verify directly that $X^6 Y^{-6} \in \Ncl{r_*}_{F(X, Y)}$, put $Z = Y^{-3} X^2$: imposing $r_* = Z^2 X^2 = 1$ gives $Z^2 = X^{-2}$, so $Z$ commutes with $X^2$, hence $Y^{-3} = Z X^{-2}$ also commutes with $X^2$; from $[Y^{-3}, X^2] = 1$ we obtain $(Y^{-3} X^2)^2 = Y^{-6} X^4$, so $Y^{-6} X^4 = Z^2 = X^{-2}$ and therefore $X^6 = Y^6$. Exchanging the interior vertex to $(3, 2)$ yields $Y^{-4} X^3 Y^{-2} X^3$.

Now consider the separated word $u = x_6^6 x_0^6 \in F(x, T)$ ($d = 6$, $k = 6$, $\ell = -6$). By Corollary~\ref{cor:opposite-prime-power}, $d_{\mathrm{odd}} = 3$ has divisors $1$ and $3$, selecting the positive widths $e = 6$ and $e = 2$. Each positive width contributes $N(6, -6) = N(6, 6) = 6$ classes by substituting $(X,Y)\mapsto(x_e,x_0^{-1})$ in the representatives just found for $N(6,6)$, while width $0$ contributes the $\tau(6) = 4$ base classes $x_0, x_0^2, x_0^3, x_0^6$, yielding $4 + 6 + 6 = 16$ unoriented and $32$ ordinary normal-root classes.
\end{example}

\begin{example}[Non-unit multiplier and dual signs]\label{ex:nonprimitive-transport}
Consider $u = x_2^{18} x_0^{-8} \in F(x, T)$, so $d = 2$, $k = 18$, $\ell = 8$, and $g = s = 2$. By Theorem~\ref{thm:separated}(2)--(3):
\begin{itemize}
\item Width $0$ contributes $\tau(2) = 2$ base classes, represented by $x_0$ and $x_0^2$.
\item Width $e = 2$ ($r = 1$) has unique pair $(v, w) = (9, 4)$ ($18 = 2 \cdot 9^1$, $8 = 2 \cdot 4^1$), contributing $N(18, 8) = 14$ classes.
\item Width $e = 1$ ($r = 2$) solves $18 = 2 v^2$ ($v > 0$) and $8 = 2 w^2$ ($w \in \Z$), giving $v = 3$ and \emph{both} signs $w = +2$ and $w = -2$, so $(s v, s w) \in \{(6, 4), (6, -4)\}$. Each branch contributes $N(6, 4) = 5$ classes, including $x_1^6 x_0^{-4}$ from $w = +2$ and $x_1^6 x_0^4$ from $w = -2$, verified directly by
\[
x_2^{18} = (x_2^6)^3 = (x_1^{\pm 4})^3 = (x_1^6)^{\pm 2} = (x_0^{\pm 4})^{\pm 2} = x_0^8.
\]
Dropping the common factor $s = 2$ to the coprime pair $(3, \pm 2)$ would lose classes. For instance, the map $F(x,T)\to\Z/2\Z$ taking $x$ to the nonzero element and $T$ to zero kills $x_1^6x_0^{-4}$ but detects $x_1^3x_0^{\mp2}$.
\end{itemize}
In total, $x_2^{18} x_0^{-8}$ has $2 + 14 + 5 + 5 = 26$ unoriented and $52$ ordinary normal-root classes.
\end{example}

\section{Verification and reproducibility}\label{sec:checks}

We summarize the exact boundary between the mathematical proofs in this paper, related Lean~4 developments with different specifications, and deterministic finite regression checks.

\subsection*{Formalization status and related Lean~4 developments}
We know of no Lean verification of Theorems~\ref{thm:independent} and~\ref{thm:separated} as stated. The strict-chain bijection, the fold test and relator extraction in Proposition~\ref{prop:interval-fold}, and the polynomial-time guarantees rely on the written arguments. Two related developments have narrower interfaces.
\begin{enumerate}
\item \emph{Lean~4.37.1 fixed-abelianization package~\cite{MemarzanjanyNormalRoots2026}.} Built against Lean and Mathlib~\texttt{v4.37.1} (adapting the free-factor Freiheitssatz in \texttt{NormalRoots/\allowbreak Forest.lean} from Anthropic's \emph{Quantum topology in Lean}, commit \texttt{4934c65b02a1}, under Apache-2.0), this standalone package verifies seven theorems in namespace \texttt{NormalRoots}: \texttt{orientation} (doubling a given exact list for a nonidentity input in rank two), \texttt{odd\_\allowbreak prime\_\allowbreak list} ($x_d^p x_0^p$ for odd prime $|p|$), \texttt{family\_\allowbreak counts} and \texttt{no\_\allowbreak abelianization\_\allowbreak bound} ($x_{3^n}^3 x_0^3$ having $2n + 4$ unoriented and $4n + 8$ ordinary classes at abelianization $(6, 0)$), \texttt{two\_\allowbreak power\_\allowbreak bound} and \texttt{two\_\allowbreak power\_\allowbreak complete} (the divisor-multiplicity bound~\eqref{eq:divisor-ceiling} via commutation tables and laminar cuts), and \texttt{four\_\allowbreak fifteen} ($N(4,15)=9$, for $X^4 T^{-15}$ in the package notation). It includes no executable chain-fold table, straight-line program output, or running-time theorem.
\item \emph{Earlier enumeration in Lean~4.34.1.} The private development gives complete lists for $X^p T^q$ ($pq\ne0$), corresponding to $N(p,-q)$ here. It uses special-case formulas and, for the general case, a Euclidean normalization and a search through a finite ball. At candidate width $e$ the search radius is $2^{((2e+1)(N_e+1))^2}$ with $N_e=2(|p|+|q|)\sum_{i=0}^e |\psi(T^i X T^{-i})|$, where $\psi$ is the inverse normalization map and length is reduced word length. The list bound $2^{|pq|}$ concerns the independent two-power call. The separated-word results include cyclic bases, the outside list for unequal abelianizations, and full lists given either independent abelianizations or an exact common-root list in the base. They use a different argument for cyclic window intersections. They give no polynomial-time guarantee or disjoint counting sum~\eqref{eq:separated-sum}.
\end{enumerate}

\subsection*{Reproducible finite computational checks}
We used standard-library Python~3.12.3 with assertions enabled. The following finite checks use signed generator indices, stack cancellation and the least cyclic rotation over a word and its inverse after cyclic reduction. For ordinary conjugacy we omit the inverse from that minimum.
\begin{itemize}
\item \emph{Two-power tables, witness expansion, and prime powers:} Across all $144$ positive pairs $1 \le m, n \le 12$ and all four sign combinations ($576$ signed tables, $2{,}140$ representatives), the reference program checks $N(m, n) = N(n, m)$, agreement between straight-line program evaluations and expanded canonical representatives, doubling to $2 N(m, n)$ ordinary classes, divisibility of every representative's exponent vector into $(p,-q)$ for each signed input $(p,q)$, and $N(m, n) \le \min(\tau(m)^{\Omega(n)}, \tau(n)^{\Omega(m)})$. It confirms the classification profiles of $(4, 15)$ ($9$ accepted, $0$ fold-rejected, $0$ index-rejected), $(8, 9)$ ($8, 2, 0$; Table~\ref{tab:eight-nine}), $(6, 6)$ ($6, 0, 8$; Example~\ref{ex:six-six}), and $(12, 18)$ ($15, 0, 69$), plus $N(p^\alpha, p^\beta) = 1 + \min(\alpha, \beta)$ across all $48$ pairs $p \in \{2, 3, 5\}$, $0 \le \alpha, \beta \le 3$.
\item \emph{Separated words.} For the $792$ triples $1\le d\le6$, $1\le |k|,|\ell|\le6$, $k\ne\ell$, the union size agreed with the sum including $\tau(g)$ and ordinary counts doubled. Checks included $k=-\ell=p$ at $p=2,3,5$ and $d=3^n$ for $0\le n\le3$, and the totals $16$ and $26$ in Examples~\ref{ex:six-six} and~\ref{ex:nonprimitive-transport}. For $(d,U,V)$ equal to $(3,a^2,ba^3b^{-1})$, $(3,[a,b],a^2)$, $(3,ab^2a^{-1},ab^{-2}a^{-1})$ and $(4,ab,(ab)^4)$, the outside counts were respectively $2,1,4,3$. Over all assignments of $x,T$ in $S_3$ and all representatives for triples $(3,2,-2)$, $(2,4,1)$, $(2,1,4)$, $(1,-3,2)$ and $(3,3,-3)$, the $366$ cases killing a root all killed the input, while $156$ killed only the input.
\item \emph{Cross-checks.} Two earlier path implementations agreed on $199$ signed two-power inputs. One of them also matched $910$ cyclic and $174$ higher-rank outside lists. An independent implementation used explicit vertex replacement and path labels in two fold orders, matching the signed tables above. On the $81$ positive ordered pairs $m,n\le9$, all $233$ representatives also passed a direct normal-closure test. Rewrite the relator in the Euclidean basis $(z,t)$, replacing each $z^{\pm1}$ at current $t$-height $i$ by $z_i^{\pm1}$. Cyclically reduce and shift the lowest index to zero. The highest letter occurs once, so solve for it and use translated copies to eliminate successively the highest indices of the similarly rewritten input, shifted to start at minimum index zero. Free reduction gave the empty word in every case.
\end{itemize}
These finite checks test implementation consistency and concrete examples only; the general statements rest solely on the proofs above.

\bibliographystyle{amsplain}
\bibliography{references}

@incollection{Collins2004,
  author    = {Collins, Donald J.},
  title     = {Intersections of {M}agnus subgroups of one-relator groups},
  booktitle = {Groups: Topological, Combinatorial and Arithmetic Aspects},
  editor    = {M{\"u}ller, Thomas W.},
  series    = {London Mathematical Society Lecture Note Series},
  volume    = {311},
  pages     = {255--296},
  publisher = {Cambridge University Press},
  address   = {Cambridge},
  year      = {2004}
}

@article{Collins2008,
  author    = {Collins, Donald J.},
  title     = {Intersections of conjugates of {M}agnus subgroups of one-relator groups},
  journal   = {Geometry \& Topology Monographs},
  volume    = {14},
  pages     = {135--171},
  year      = {2008},
  note      = {doi:10.2140/gtm.2008.14.135, arXiv:0904.1358}
}

@article{KarrassPietrowskiSolitar1973,
  author  = {Karrass, Abraham and Pietrowski, Alfred and Solitar, Donald},
  title   = {Finite and infinite cyclic extensions of free groups},
  journal = {Journal of the Australian Mathematical Society},
  volume  = {16},
  number  = {4},
  pages   = {458--466},
  year    = {1973}
}

@book{Kourovka2026,
  editor    = {Khukhro, Evgeny I. and Mazurov, Victor D.},
  title     = {Unsolved Problems in Group Theory. {T}he {K}ourovka {N}otebook},
  edition   = {21},
  publisher = {Sobolev Institute of Mathematics},
  address   = {Novosibirsk},
  year      = {2026},
  note      = {Problem 15.102 (W.~Magnus, communicated by V.~E.~Shpilrain), p.~100}
}

@misc{LintonNybergBrodda2025,
  author       = {Linton, Marco and Nyberg-Brodda, Carl-Fredrik},
  title        = {The theory of one-relator groups: history and recent progress},
  howpublished = {arXiv:2501.18306 [math.GR]},
  year         = {2025}
}

@book{LyndonSchupp1977,
  author    = {Lyndon, Roger C. and Schupp, Paul E.},
  title     = {Combinatorial Group Theory},
  series    = {Ergebnisse der Mathematik und ihrer Grenzgebiete},
  volume    = {89},
  publisher = {Springer-Verlag},
  address   = {Berlin--New York},
  year      = {1977}
}

@article{Magnus1930,
  author  = {Magnus, Wilhelm},
  title   = {{\"U}ber diskontinuierliche {G}ruppen mit einer definierenden {R}elation. ({D}er {F}reiheitssatz)},
  journal = {Journal f{\"u}r die reine und angewandte Mathematik},
  volume  = {163},
  pages   = {141--165},
  year    = {1930}
}

@article{Magnus1935,
  author  = {Magnus, Wilhelm},
  title   = {Beziehungen zwischen {G}ruppen und {I}dealen in einem speziellen {R}ing},
  journal = {Mathematische Annalen},
  volume  = {111},
  number  = {1},
  pages   = {259--280},
  year    = {1935}
}

@article{McCool1991,
  author  = {McCool, James},
  title   = {A class of one-relator groups with centre},
  journal = {Bulletin of the Australian Mathematical Society},
  volume  = {44},
  number  = {2},
  pages   = {245--252},
  year    = {1991}
}

@article{McCool2000,
  author  = {McCool, James},
  title   = {Free group roots of $a^k b^\ell$ and $[a^k,b]$},
  journal = {International Journal of Algebra and Computation},
  volume  = {10},
  number  = {3},
  pages   = {339--347},
  year    = {2000},
  note    = {doi:10.1142/S0218196700000133}
}

@misc{MemarzanjanyNormalRoots2026,
  author       = {Memarzanjany, Fereydoun},
  title        = {Normal roots at fixed abelianization},
  howpublished = {Archived Lean 4.37.1 formalization, project \texttt{Thraetaona/\allowbreak math-conjectures}, commit \texttt{4e7841addac6} (access unconfirmed), directory \texttt{geometric-group-theory/\allowbreak normal-roots}},
  year         = {2026}
}

@article{Metaftsis1999,
  author  = {Metaftsis, Vasileios},
  title   = {An algorithm for stem products and one-relator groups},
  journal = {Proceedings of the Edinburgh Mathematical Society (Series 2)},
  volume  = {42},
  number  = {1},
  pages   = {37--42},
  year    = {1999}
}

@article{Minkowski1887,
  author  = {Minkowski, Hermann},
  title   = {Zur {T}heorie der positiven quadratischen {F}ormen},
  journal = {Journal f{\"u}r die reine und angewandte Mathematik},
  volume  = {101},
  pages   = {196--202},
  year    = {1887}
}

@article{Moldavanskii1967,
  author  = {Moldavanskii, David I.},
  title   = {Certain subgroups of groups with a single defining relation},
  journal = {Sibirskii Matematicheskii Zhurnal},
  volume  = {8},
  number  = {6},
  pages   = {1370--1384},
  year    = {1967},
  note    = {English translation in \emph{Siberian Mathematical Journal} \textbf{8} (1967), 1039--1048}
}

@article{Pietrowski1974,
  author  = {Pietrowski, Alfred},
  title   = {The isomorphism problem for one-relator groups with non-trivial centre},
  journal = {Mathematische Zeitschrift},
  volume  = {136},
  number  = {2},
  pages   = {95--106},
  year    = {1974}
}

@book{Serre1980,
  author    = {Serre, Jean-Pierre},
  title     = {Trees},
  publisher = {Springer-Verlag},
  address   = {Berlin--New York},
  year      = {1980},
  note      = {Translated from the French by John Stillwell}
}

@misc{ShpilrainF27,
  author       = {Shpilrain, Vladimir},
  title        = {Open problems in combinatorial and geometric group theory: {P}roblem {F}27 ({W}.~{M}agnus)},
  howpublished = {Online problem list at \url{https://shpilrain.ccny.cuny.edu/gworld/problems/probfree.html}},
  year         = {n.d.},
  note         = {Problem F27 and accompanying background note}
}

@article{Stallings1983,
  author  = {Stallings, John R.},
  title   = {Topology of finite graphs},
  journal = {Inventiones Mathematicae},
  volume  = {71},
  number  = {3},
  pages   = {551--565},
  year    = {1983}
}

@article{Steinberg1986,
  author  = {Steinberg, Arthur},
  title   = {On roots of $a^k b^l$},
  journal = {Mathematische Zeitschrift},
  volume  = {192},
  number  = {1},
  pages   = {1--8},
  year    = {1986}
}

\end{document}